\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.2in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,fit}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\makeatletter
\appto\th@plain{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\appto\th@plain{\@setpar{\if@newlist\else{\@@par}\nobreak\fi}}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.3\linespacing\@plus.7\linespacing}{.65\linespacing}{\normalfont\scshape\centering}}
\makeatother
\newcommand{\keeptogether}{\interlinepenalty=10000\predisplaypenalty=10000\postdisplaypenalty=10000\relax}
\AtBeginEnvironment{theorem}{\keeptogether}
\AtBeginEnvironment{lemma}{\keeptogether}
\AtBeginEnvironment{proposition}{\keeptogether}
\AtBeginEnvironment{corollary}{\keeptogether}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\by}[1]{\overset{\raisebox{1.6pt}{\text{\tiny #1}}}}
\hypersetup{pdftitle={The optimal exponential base for moment comparison on the discrete cube},pdfauthor={David Turturean}}

\begin{document}

\title[Moment comparison on the discrete cube]{The optimal exponential base for moment comparison on the discrete cube}
\author{David Turturean}
\email{davidturturean@gmail.com}

\begin{abstract}
We prove that for all $1\le p\le q<\infty$ the number $\sqrt{2q/p-1}$ is the least constant $C$ such that,
for all $d$ and $n$, $\lVert f\rVert_q\le C^d\lVert f\rVert_p$ for every function $f$ of degree at most $d$ on
the discrete cube $\{-1,1\}^n$ with the uniform probability. For $p=2$ the least constant was known, and the inequality is Bonami's; for even integers $p$ the inequality follows from the case $p=2$. For $p=1$ and $q=2$ the least
constant was known to lie between $\sqrt3$ and $2.408\ldots$, by a theorem of Ivanisvili and Xie, and it equals
their lower bound.
The same inequality holds for functions with values in an arbitrary normed space, where it was known with a larger constant $C$,
and for polynomials in independent Gaussian variables.
\end{abstract}

\maketitle

\section*{AI disclosure}

{\setlength{\emergencystretch}{2.5em}
The theorems of this paper and their proofs were obtained using \mbox{GPT-6.3-Astra}. The text was written by
Claude Fable~5.2, which also wrote out the proofs in full, made the constants of Section~\ref{sec:lower} explicit
and worked out the comparison with earlier bounds in Section~\ref{sec:earlier}. David Turturean is responsible for the paper.\par}

\linespread{1.08}\selectfont

\section{Introduction}\label{sec:intro}

Let $\Omega=\{-1,1\}^n$ carry the uniform probability, and write $\norm f_s=(\E\abs f^s)^{1/s}$ for a function
$f\colon\Omega\to\C$ and $1\le s<\infty$. Every such $f$ is a combination of the products
$\chi_S(x)=\prod_{i\in S}x_i$, $S\subset\{1,\dots,n\}$, and the \emph{degree} of $f$ is the largest $\abs S$
for which $\chi_S$ has a nonzero coefficient in $f$.

On the functions of degree at most $d$ any two of the norms $\norm\cdot_s$ are comparable, with a constant that
depends only on $d$ and on the two exponents. Eskenazis and Zhang trace this fact back at least to Bonami \cite{Bo} and Bourgain; see \cite[p.~1]{EZ}. For $p<q$ the best constant in $\norm f_q\le C\norm f_p$ grows exponentially with $d$.

For the second moment the base is known. For every $f$ of degree at most $d$ and every $q\ge2$,
\begin{equation}\label{eq:bonami}
 \norm f_q\le(q-1)^{d/2}\norm f_2 .
\end{equation}
This is a consequence of the hypercontractive inequality of Bonami \cite{Bo}; see \cite[Theorem~9.21]{OD} for
real $f$ and \cite[(195)]{EI} for complex $f$. The base $\sqrt{q-1}$ is the least possible, by an example with
Hermite polynomials \cite[Remark~4]{IT}.

For the first moment the classical bound is $\norm f_2\le e^d\norm f_1$ \cite[Theorem~9.22]{OD}. The following question was asked on MathOverflow in 2014 \cite{MO}; according to \cite[p.~3]{IX} it is
due to Noam Lifshitz.

\begin{center}
\setlength{\fboxsep}{7pt}%
\fbox{\begin{minipage}{0.86\textwidth}
``What is the minimal $C_k$, such that every $f\colon\{-1,1\}^n\to\mathbb{R}$ of degree at most $k$ satisfies
$\|f\|_2\le C_k\|f\|_1$? In particular, is it true that $C_k=\sqrt2^k$?''
\end{minipage}}
\end{center}

The function $f=\prod_{i\le k}(1+x_i)$, given in \cite{MO}, has $\norm f_2=2^{k/2}\norm f_1$, so $C_k\ge2^{k/2}$.
Eskenazis and Ivanisvili improved the classical bound to $\norm f_2\le(2.69076)^d\norm f_1$, for complex $f$
\cite[Theorem~13]{EI}, and wrote that the sharp constant in this inequality ``is still unknown'' \cite[p.~27]{EI}.

Ivanisvili and Xie \cite{IX} consider the least base: the infimum $C_*$ of the numbers $C$ such that
$\norm f_2\le C^d\norm f_1$ for all $d$, all $n$ and all real $f$ of degree at most $d$. Their Theorem~2 states
that
\[
 \sqrt3\le C_*\le2.408\ldots .
\]
The lower bound comes from the squares of Hermite polynomials and gives $C_k>2^{k/2}$ for some $k$, which answers the second part of the question. The upper bound is the value of the infimum (191) in the proof of \cite[Theorem~13]{EI}.

In this paper we prove that $C_*=\sqrt3$, and we determine the least base for every pair of exponents
$1\le p\le q<\infty$.

\begin{theorem}\label{thm:upper}
Let $1\le p\le q<\infty$, and let $f\colon\{-1,1\}^n\to\C$ have degree at most $d$. Then
\begin{equation}\label{eq:upper}
 \norm f_q\le\Bigl(\frac{2q}p-1\Bigr)^{d/2}\norm f_p .
\end{equation}
\end{theorem}

For $p=2$ the inequality \eqref{eq:upper} is Bonami's inequality \eqref{eq:bonami}. For an even integer $p$ it
follows from \eqref{eq:bonami} applied to the power $f^{p/2}$ (Section~\ref{sec:upper}).

For $p=1$ and $q=2$ the inequality \eqref{eq:upper} is $\norm f_2\le3^{d/2}\norm f_1$. Hence $C_k\le3^{k/2}$ in the question above, and $C_*\le\sqrt3$.

\begin{theorem}\label{thm:lower}
Let $1\le p\le q<\infty$ and $d\ge1$. There are an integer $n$ and a real function $f\ne0$ on $\{-1,1\}^n$ of
degree at most $d$ with
\begin{equation}\label{eq:lower}
 \norm f_q\ge\frac1{200\,(d+1)^{3/4}}\Bigl(\frac{2q}p-1\Bigr)^{d/2}\norm f_p .
\end{equation}
In particular, for every $0\le B<\sqrt{2q/p-1}$ the inequality $\norm f_q\le B^d\norm f_p$ fails for some $d$, $n$ and
some real $f$ of degree at most $d$.
\end{theorem}

For $p=2$ this is the known optimality of the base in \eqref{eq:bonami}. For $p=1$ and $q=2$ the base $\sqrt3$ in
\eqref{eq:lower} is the lower bound of Ivanisvili and Xie, and their functions give the base $\sqrt{2q-1}$ for
$p=1$ and every $q$ (Section~\ref{sec:earlier}).

By Theorems~\ref{thm:upper} and~\ref{thm:lower}, $\sqrt{2q/p-1}$ is the least number $B$ such that
$\norm f_q\le B^d\norm f_p$ for all $d$, all $n$ and all $f$ of degree at most $d$, both for real and for complex $f$. In particular the constants of the question satisfy
\[
 \frac{3^{k/2}}{200\,(k+1)^{3/4}}\le C_k\le3^{k/2} .
\]
For $k=1$ the constant is $C_1=\sqrt2$, by an inequality of Szarek (Section~\ref{sec:earlier}).

The proof of Theorem~\ref{thm:upper} gives the same inequality for maxima of several functions and for functions
with values in a normed space. A function with values in a vector space has degree at most $d$ if its expansion
in the products $\chi_S$, with vectors as coefficients, has only terms with $\abs S\le d$.

\begin{theorem}\label{thm:normed}
Let $1\le p\le q<\infty$.

\textup{(a)} Let $f_1,\dots,f_J\colon\{-1,1\}^n\to\C$ have degree at most $d$, and let $F=\max_j\abs{f_j}$. Then
$\norm F_q\le(2q/p-1)^{d/2}\norm F_p$.

\textup{(b)} Let $E$ be a normed space over $\R$ or $\C$ and let $f\colon\{-1,1\}^n\to E$ have degree at most $d$.
Then
\[
 \bigl(\E\norm f_E^q\bigr)^{1/q}\le\Bigl(\frac{2q}p-1\Bigr)^{d/2}\bigl(\E\norm f_E^p\bigr)^{1/p}.
\]
\end{theorem}

Eskenazis and Ivanisvili \cite[Corollary~2]{EI} proved an inequality of this form for $1<p<q$ and values in an
arbitrary Banach space, with a larger base (Section~\ref{sec:earlier}), and by H\"older's inequality their bound
passes to $p=1$ \cite[Remark~22]{EI}.

By the central limit theorem the inequalities pass to polynomials in Gaussian variables.

\begin{corollary}\label{cor:gauss}
Let $1\le p\le q<\infty$, let $G$ be a standard Gaussian vector in $\R^k$, and let $P$ be a polynomial of degree at
most $d$ on $\R^k$ with values in a normed space $E$. Then
$(\E\norm{P(G)}_E^q)^{1/q}\le(2q/p-1)^{d/2}(\E\norm{P(G)}_E^p)^{1/p}$. For $k=1$ and the real
polynomial $P(x)=H_d(\sqrt{2/p}\,x)$, where $H_d$ is the Hermite polynomial of degree $d$ with leading coefficient
$1$ for the standard Gaussian measure (Section~\ref{sec:lower}),
\[
 \bigl(\E\abs{P(G)}^q\bigr)^{1/q}\ge\frac1{161\,(d+1)^{3/4}}\Bigl(\frac{2q}p-1\Bigr)^{d/2}\bigl(\E\abs{P(G)}^p\bigr)^{1/p}.
\]
\end{corollary}

For scalar polynomials and $p=2$ it was known that the least base on Gaussian space is $\sqrt{q-1}$ (Janson
\cite[Remark~5.11]{J}; see O'Donnell's answer in \cite{MO}). For scalar polynomials and even integers $p$ the first inequality of Corollary~\ref{cor:gauss} follows from the case $p=2$, as on the cube. For $p=1$ and $q=2$ Ivanisvili and Xie
obtain their lower bound from the norms of the polynomials $H_k^2$ in one Gaussian variable
\cite[Section~2.2]{IX}, so this lower bound holds on Gaussian space as well.

A function is homogeneous if all its terms have the same degree. For scalar homogeneous functions the constants of
Ivanisvili and Tkocz \cite[Theorem~2]{IT} are at most $(2q/p-1)^{d/2}$ for all $1\le p\le q$, so for these
functions \eqref{eq:upper} is contained in their theorem (Section~\ref{sec:earlier}).

The proof of Theorem~\ref{thm:upper} for $1\le p\le2$ uses an analytic family of functions, the chain rule for relative
entropy, and a seminorm that is defined from the degree and the weight $\abs f^{2-p}$
(Section~\ref{sec:outline}, Figure~\ref{fig:map}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  st/.style={draw, rounded corners=2pt, align=flush center, font=\scriptsize, text width=2.5cm, minimum height=0.95cm, inner sep=2.5pt},
  th/.style={st, line width=0.9pt},
  ar/.style={-{Stealth[length=4pt]}, line width=0.45pt},
  x=1cm, y=1cm]
 \node[st] (four) at (0,2.0) {Lemma~\ref{lem:foursigns}\\four numbers};
 \node[st] (find) at (3.1,2.0) {Lemma~\ref{lem:firstinduction}\\induction for $p=1$};
 \node[th] (first) at (6.2,2.0) {Theorem~\ref{thm:upper}, $p=1$\\second proof};
 \node[st] (mult) at (9.3,2.0) {Lemma~\ref{lem:mult}\\multiplication\\by $x_i$};
 \node[st] (angle) at (0,0) {Lemma~\ref{lem:angle}\\angle between\\the two halves};
 \node[st] (ind) at (3.1,0) {Lemma~\ref{lem:induction}\\induction over\\the coordinates};
 \node[st] (corN) at (9.3,0) {Corollary~\ref{cor:N}\\bound for $N$};
 \node[th] (up) at (12.4,0) {Theorem~\ref{thm:upper}\\for $1\le p\le2$};
 \node[st] (fam) at (0,-1.75) {Lemma~\ref{lem:family}\\analytic families};
 \node[st] (pt) at (3.1,-1.75) {Lemma~\ref{lem:pointbound}\\point masses};
 \node[st] (diag) at (6.2,-1.75) {Proposition~\ref{prop:diagonal}\\diagonal bound};
 \node[th] (up2) at (12.4,-1.75) {Theorem~\ref{thm:upper}\\for $p>2$};
 \node[st] (ext) at (0,-3.5) {Lemma~\ref{lem:extension}\\the product $G$};
 \node[st] (P) at (3.1,-3.5) {Lemma~\ref{lem:P}\\entropy and\\the choice of $b_i$};
 \node[th] (normed) at (9.3,-3.5) {Theorem~\ref{thm:normed}\\maxima and\\normed spaces};
 \node[th] (gauss) at (12.4,-3.5) {Corollary~\ref{cor:gauss}\\Gaussian space};
 \node[st] (var) at (0,-5.75) {Lemma~\ref{lem:variance}\\second moment\\of $H_d$};
 \node[st] (nik) at (3.1,-5.75) {Lemma~\ref{lem:nikolskii}\\a Nikolskii\\inequality};
 \node[st] (her) at (6.2,-5.75) {Proposition~\ref{prop:hermite}\\the Gaussian\\example};
 \node[th] (low) at (9.3,-5.75) {Theorem~\ref{thm:lower}\\the least base};
 \node[st] (clt) at (12.4,-5.75) {Lemma~\ref{lem:clt}\\from Gaussian\\variables to signs};
 \draw[ar] (four) to (find); \draw[ar] (find) to (first); \draw[ar] (angle.north east) to (find.south west);
 \draw[ar] (mult) to (first); \draw[ar] (mult) to (corN);
 \draw[ar] (angle) to (ind); \draw[ar] (ind) to (corN); \draw[ar] (corN) to (up); \draw[ar] (up) to (up2);
 \draw[ar] (fam) to (pt); \draw[ar] (ext.north east) to (pt.south west); \draw[ar] (ext) to (P);
 \draw[ar] (pt) to (diag); \draw[ar] (P.north east) to (diag.south west); \draw[ar] (diag.north east) to (corN.south west);
 \draw[ar, dashed] (corN) to (normed);
 \draw[ar] (normed) to (gauss); \draw[ar] (clt) to (gauss); \draw[ar] (her.north east) to ([xshift=12pt]gauss.south west);
 \draw[ar] (nik) to (her); \draw[ar] (her) to (low); \draw[ar] (clt) to (low);
 \draw[ar] (var.south) to[out=-20,in=200] (her.south);
\end{tikzpicture}
\caption{The statements used in the proofs of Theorems~\ref{thm:upper}, \ref{thm:lower}, \ref{thm:normed} and of Corollary~\ref{cor:gauss}, and their dependence. A solid arrow from $A$ to $B$ means that the proof of $B$ uses $A$.
The dashed arrow means that the proof of Theorem~\ref{thm:normed} repeats, for another chain of subspaces, the
argument that leads to Corollary~\ref{cor:N} and Theorem~\ref{thm:upper}.}\label{fig:map}
\end{figure}

\section{Outline of the proofs}\label{sec:outline}
\subsection*{The upper bound for $1\le p\le2$}
Let $q>p$ and $r=(2q/p-1)^{-1/2}$, and let $\chi=x_1\cdots x_n$. If $f$ has degree at most $d$, then $\chi f$ has
only terms of degree at least $n-d$. Since $\abs\chi=1$, the functions $f$ and $\chi f$ have the same norms, so by duality the inequality \eqref{eq:upper} says that
\[
 \abs{\E\,\chi f\,\overline h}\le r^{-d}\,\norm f_p\,\norm h_{q'}\qquad\text{for every function }h,
\]
where $q'=q/(q-1)$. Eskenazis and Zhang \cite[Proposition~1]{EZ} formulate moment comparison for real functions in
this way, as a comparison of distances to the space of functions of high degree.

We work in the space $L_2(W)$ with the weight $W=\abs f^{2-p}$. In this space the function $\chi f/W$ has norm
$\norm f_p^{p/2}$ and is orthogonal to the functions of degree less than $n-d$.

Let $\Pi_k$ be the orthogonal projection, in $L_2(W)$, onto the functions of degree at most $k$ that are
orthogonal to those of degree at most $k-1$, and put
\[
 N(h)^2=\sum_kr^{-2k}\norm{\Pi_kh}_{L_2(W)}^2 .
\]
In $L_2(W)$ the pairing of $\chi f/W$ with $h$ is $\E\,\chi f\,\overline h$, and only the terms $\Pi_kh$ with
$k\ge n-d$ contribute to this pairing. Hence
$\abs{\E\,\chi f\,\overline h}$ is at most $r^{n-d}N(h)\norm f_p^{p/2}$, and it remains to prove
\[
 N(h)\le r^{-n}\,\norm f_p^{1-p/2}\,\norm h_{q'} .
\]

Multiplication by a coordinate $x_i$ raises $N$ by at most the factor $r^{-1}$ (Lemma~\ref{lem:mult}). This inequality bounds the angle, with respect to $N$, between functions supported on the two halves $\{x_i=1\}$ and
$\{x_i=-1\}$ of the cube (Lemma~\ref{lem:angle}). An induction over the coordinates, with the two-point
inequality of Bonami, then bounds $N(h)$ by a norm of $h$ weighted with the \emph{diagonal}
$m(x)=2^nN(\mathbf 1_{\{x\}})^2$ (Lemma~\ref{lem:induction}).

The diagonal satisfies $\norm m_{a\alpha}\le a^n\norm W_\alpha$, with $a=q/p$ and
$\alpha=p/(2-p)$, where $\alpha=\infty$ for $p=2$ (Proposition~\ref{prop:diagonal}). Constant weights give equality.

\subsection*{The diagonal bound}
Let $G(w,\cdot)=\sum_kw^kG_k$ be analytic in $w$ near the closed unit disc, with $G_k$ of degree at most $k$.
Then $N(G(r,\cdot))^2$ is at most the mean of $\norm{G(w,\cdot)}_{L_2(W)}^2$ over the unit circle with respect to
the Poisson measure of the point $r$ (Lemma~\ref{lem:family}).

For the point mass at $x$ we use an explicit product $G$ with parameters $b_1,\dots,b_n\in[-1,1]$
(Lemma~\ref{lem:extension}). For $p<2$ the resulting bound for $(m(x)/a^n)^\alpha$ is the product of a normalizing
factor and an integral of $W^\alpha$ against a ratio of two product densities on the cube, and for $p=2$ the bound
is $m(x)\le a^n\max W$ (Lemma~\ref{lem:pointbound}).

Given a probability $P$ on the cube, we take for $b_i$ the conditional mean of the $i$-th coordinate given the
earlier ones. For a random point $x$ with law $P$ the ratio then has mean $1$, and the normalizing factor is controlled by the relative
entropy of $P$ through the chain rule (Lemma~\ref{lem:P}). We take $P$ proportional to a power of $m$, and the terms
with the mean of $\ln m$ then cancel.

Friedgut and R\"odl \cite{FR} proved a hypercontractive estimate by entropy, and Friedgut \cite{Fr} proved the
hypercontractive inequality with the chain rule for entropy.

\subsection*{The other exponents, normed spaces and the lower bound}
For $p>2$ Theorem~\ref{thm:upper} follows from the case $1\le p\le2$ applied to a power of $f$. For $p=1$ there
is a shorter proof, in which the diagonal bound is replaced by an inequality for four nonnegative numbers
(Lemma~\ref{lem:foursigns}).

Theorem~\ref{thm:normed} is proved by the same argument, with the functions of degree at most $k$ replaced by their
products with the functions $f_j/F$ (Section~\ref{sec:normed}).

The examples for Theorem~\ref{thm:lower} are the polynomials $H_d(\sqrt{2/p}\,x)$ in one Gaussian variable, and the central limit theorem gives functions on the cube (Section~\ref{sec:lower}).

\section{Notation and standard facts}\label{sec:prelim}

\subsection*{Functions on the cube}
Throughout, $n\ge0$ is an integer, $\Omega=\{-1,1\}^n$, and $U$ is the uniform probability on $\Omega$; for $n=0$
the cube is a single point. We write $\E$ for the mean with respect to $U$, and $\norm f_\infty=\max\abs f$. For $1<s<\infty$ the conjugate exponent is
$s'=s/(s-1)$.

Let $[n]=\{1,\dots,n\}$ and $\chi=\chi_{[n]}$. Every function $f$ on $\Omega$ with values in $\C$ or in a real or complex vector space has a unique expansion
$f=\sum_S\widehat f(S)\,\chi_S$ over the sets $S\subset[n]$. The function $0$ has degree $-\infty$.

Since $x_i^2=1$, a product of
functions of degrees $d_1$ and $d_2$ has degree at most $d_1+d_2$, the functions $f$ and $\overline f$ have the same
degree, and
\begin{equation}\label{eq:chi}
 \chi\,\chi_S=\chi_{[n]\setminus S},\qquad\text{so that}\qquad \E\,\chi\,f\,\overline\vartheta=0
 \quad\text{if }\deg f\le d\text{ and }\deg\vartheta\le n-d-1 .
\end{equation}
The mean is $0$ because, by the first formula, $\chi f$ is a combination of the $\chi_T$ with $\abs T\ge n-d$, while
$\vartheta$ is a combination of the $\chi_T$ with $\abs T\le n-d-1$, and different $\chi_T$ are orthogonal.

\subsection*{The two-point inequality}
Let $\varepsilon$ be a uniform random sign. For real numbers $\beta_0,\beta_1$ and $1<t_1\le t_2<\infty$,
\begin{equation}\label{eq:twopoint}
 \bigl(\E\abs{\beta_0+\rho\,\beta_1\varepsilon}^{t_2}\bigr)^{1/t_2}\le\bigl(\E\abs{\beta_0+\beta_1\varepsilon}^{t_1}\bigr)^{1/t_1}
 \qquad\text{whenever }0\le\rho\le\sqrt{\frac{t_1-1}{t_2-1}} .
\end{equation}
The inequality is due to Bonami \cite{Bo}; see \cite[Sections~9.3 and~10.1]{OD}.

\subsection*{The Poisson measure}
Let $0<r<1$, and let $\mu_r$ be the probability measure on the unit circle $\{w=e^{\mathrm i\theta}\}$ with density
\[
 \frac{1-r^2}{\abs{1-rw}^2}
\]
with respect to $d\theta/2\pi$. If a function $u$ is harmonic on a disc $\{\abs w<R\}$ with $R>1$, then
\begin{equation}\label{eq:meanvalue}
 \int u\,d\mu_r=u(r) .
\end{equation}
This is the Poisson integral formula at the point $r$. By linearity \eqref{eq:meanvalue} also holds for analytic
functions on $\{\abs w<R\}$ with values in $\C$ or in a finite-dimensional complex space, because the real and
imaginary parts of their coordinates are harmonic. It holds for $\ln\abs u$ if $u$ is analytic without zeros on
this disc, because $\ln\abs u$ is then harmonic.

Put
\begin{equation}\label{eq:lambda}
 \lambda(w)=\frac{2r\cos\theta}{1+r^2}\qquad(w=e^{\mathrm i\theta}).
\end{equation}
Then $\abs\lambda\le2r/(1+r^2)<1$, and $\abs{1-rw}^2=1+r^2-2r\cos\theta=(1+r^2)(1-\lambda)$, so
\begin{equation}\label{eq:lambdafacts}
 (1-\lambda)\,d\mu_r=\frac{1-r^2}{1+r^2}\,\frac{d\theta}{2\pi}
 \qquad\text{and}\qquad\int\lambda^2\,d\mu_r=\frac{2r^2}{1+r^2} .
\end{equation}
For the second formula, $\cos^2\theta=\frac12(1+\operatorname{Re}w^2)$, and $\int\operatorname{Re}w^2\,d\mu_r=r^2$ by
\eqref{eq:meanvalue}, so
\[
 \int\lambda^2\,d\mu_r=\frac{4r^2}{(1+r^2)^2}\cdot\frac{1+r^2}2=\frac{2r^2}{1+r^2} .
\]

\subsection*{Relative entropy}
For $u\in[-1,1]$ let
\begin{equation}\label{eq:phi}
 \phi(u)=\frac{1+u}2\ln(1+u)+\frac{1-u}2\ln(1-u)=\sum_{k\ge1}\frac{u^{2k}}{2k\,(2k-1)},
\end{equation}
with $0\ln0=0$. The number $\phi(u)$ is the relative entropy, with respect to the uniform sign, of the law of a sign
with mean $u$. For $\abs u<1$ the series is obtained by integrating $\phi''(u)=1/(1-u^2)=\sum_{k\ge1}u^{2k-2}$ twice
from $0$, since $\phi(0)=\phi'(0)=0$; it holds at $u=\pm1$ because both sides are continuous on $[-1,1]$. The
coefficients of the series are positive and $\lambda^{2k}\le\lambda^2$ for $k\ge1$, so
\begin{equation}\label{eq:philambda}
 \phi(\lambda u)\le\lambda^2\,\phi(u)\qquad(\abs\lambda\le1,\ \abs u\le1).
\end{equation}

Let $P$ be a probability on $\Omega$ and $X=(X_1,\dots,X_n)$ a random point with law $P$. For $x\in\Omega$ and
$1\le i\le n$ write $x_{<i}=(x_1,\dots,x_{i-1})$, called a prefix of $x$, and
\begin{equation}\label{eq:bias}
 b_i(x_{<i})=\E_P\bigl[X_i\mid X_{<i}=x_{<i}\bigr]\in[-1,1],
\end{equation}
with the value $0$ if the event $\{X_{<i}=x_{<i}\}$ has probability $0$.

The relative entropy
$D(P\|U)=\sum_xP(x)\ln\bigl(2^nP(x)\bigr)$ satisfies the chain rule
\begin{equation}\label{eq:chain}
 D(P\|U)=\sum_{i=1}^n\E_P\,\phi\bigl(b_i(X_{<i})\bigr).
\end{equation}
For the proof let $P(x)>0$. The conditional probability of $X_i=x_i$ given $X_{<i}=x_{<i}$ is
$\frac12\bigl(1+x_ib_i(x_{<i})\bigr)$, and the product of these probabilities is $P(x)$, so
\[
 \ln\bigl(2^nP(x)\bigr)=\sum_{i=1}^n\ln\bigl(1+x_i\,b_i(x_{<i})\bigr) .
\]
The mean of the left side at $x=X$ is $D(P\|U)$. On the right, given a prefix $X_{<i}$ with $b_i(X_{<i})=\beta$, the
sign $X_i$ is $1$ with probability $\frac{1+\beta}2$ and $-1$ with probability $\frac{1-\beta}2$, so the conditional
mean of $\ln(1+\beta X_i)$ is $\phi(\beta)$. Taking the mean over the prefix and summing over $i$ gives
\eqref{eq:chain}.

\section{The weighted degree seminorm}\label{sec:seminorm}

In this section $0<r<1$ is any number and
\begin{equation}\label{eq:c}
 c=\frac{1-r^2}{1+r^2},\qquad\text{so that}\qquad(1+c)(1+r^2)=2\quad\text{and}\quad(1+c)(1-r^2)=2c .
\end{equation}

\subsection*{Filtrations and their seminorms}
Let $W\colon\Omega\to[0,\infty)$ be a function, called a weight, let $S_W=\{W>0\}$, and let $L_2(W)$ be the space of
complex functions on $S_W$ with the inner product $\langle g,h\rangle_W=\E\,W\,g\,\overline h$ and the norm
$\norm{h}_W$. A function on $\Omega$ is regarded as an element of $L_2(W)$ through its restriction to $S_W$. 

A \emph{filtration} is a chain of subspaces
\[
 \{0\}=V_{-1}\subset V_0\subset V_1\subset\dots\subset V_n=L_2(W)
\]
such that $x_i\,V_{k-1}\subset V_k$ for all $1\le i\le n$ and $0\le k\le n$. The filtration used in
Sections~\ref{sec:upper} to~\ref{sec:first} is the \emph{degree filtration}: $V_k$ is the space of the restrictions
to $S_W$ of the functions of degree at most $k$. Here $x_iV_{k-1}\subset V_k$ because the product of $x_i$ and a function of degree at most $k-1$ has degree at most $k$, and $V_n=L_2(W)$ because every function on $\Omega$ has degree at most $n$. 

Let $\Pi_k$ be the orthogonal projection of $L_2(W)$ onto the orthogonal complement of $V_{k-1}$ in $V_k$, and let
$D_j(h)$ be the distance in $L_2(W)$ from $h$ to $V_j$. The ranges of $\Pi_0,\dots,\Pi_n$ are orthogonal to each other, and the sum of the ranges of $\Pi_0,\dots,\Pi_j$ is $V_j$. Hence for $-1\le j\le n$
\[
 D_j(h)^2=\sum_{k>j}\norm{\Pi_kh}_W^2 .
\]
In particular $D_{-1}(h)=\norm h_W$, $D_n(h)=0$, and $\norm{\Pi_kh}_W^2=D_{k-1}(h)^2-D_k(h)^2$ for $0\le k\le n$. 

For a function $h$ on $\Omega$ define
\begin{equation}\label{eq:N}
 N(h)^2=\sum_{k=0}^nr^{-2k}\,\norm{\Pi_kh}_W^2 .
\end{equation}
Then $N$ is a Hilbert seminorm on the functions on $\Omega$, that is, $N(h)^2=\langle h,h\rangle_N$ for a positive semidefinite Hermitian form, namely $\langle g,h\rangle_N=\sum_{k=0}^nr^{-2k}\langle\Pi_kg,\Pi_kh\rangle_W$. It depends on $W$, on the filtration and on $r$. 

We insert $\norm{\Pi_kh}_W^2=D_{k-1}(h)^2-D_k(h)^2$ into \eqref{eq:N} and sum by parts. Since $D_n(h)=0$ and $r^{-2(j+1)}-r^{-2j}=(r^{-2}-1)\,r^{-2j}$, this gives
\begin{equation}\label{eq:Ndist}
 N(h)^2=D_{-1}(h)^2+(r^{-2}-1)\sum_{j=0}^{n-1}r^{-2j}\,D_j(h)^2 .
\end{equation}
The first term of \eqref{eq:Ndist} is $\norm h_W^2$ and the other terms are not negative, so $N(h)\ge\norm h_W$. For $0\le j\le n$,
\begin{equation}\label{eq:tail}
 D_{j-1}(h)^2=\sum_{k\ge j}\norm{\Pi_kh}_W^2\le r^{2j}\sum_{k\ge j}r^{-2k}\norm{\Pi_kh}_W^2\le r^{2j}\,N(h)^2 .
\end{equation}
The first inequality holds because $r^{2j-2k}\ge1$ for $k\ge j$, and the second because the sum over $k\ge j$ is a part of the sum \eqref{eq:N}.

\begin{lemma}\label{lem:mult}
For every filtration, every function $h$ on $\Omega$ and every $i$,
\begin{equation}\label{eq:mult}
 N(x_ih)\le r^{-1}N(h).
\end{equation}
\end{lemma}

\begin{proof}
Multiplication by $x_i$ preserves the norm of $L_2(W)$ and maps $V_{j-1}$ into $V_j$. Therefore, for $0\le j\le n-1$, the distance from $x_ih$ to $V_j$ is at most its distance to the subspace $x_iV_{j-1}$ of $V_j$, which is $D_{j-1}(h)$. Also $D_{-1}(x_ih)=\norm{x_ih}_W=\norm h_W=D_{-1}(h)$. By \eqref{eq:Ndist} for the function $x_ih$,
\[
 N(x_ih)^2\le D_{-1}(h)^2+(r^{-2}-1)\sum_{j=0}^{n-1}r^{-2j}D_{j-1}(h)^2
 =r^{-2}\Bigl(D_{-1}(h)^2+(r^{-2}-1)\sum_{j=0}^{n-2}r^{-2j}D_j(h)^2\Bigr),
\]
where the term $j=0$ of the first sum was added to $D_{-1}(h)^2$ and the index of the other terms was lowered by
one. By \eqref{eq:Ndist} the bracket is $N(h)^2$ without the term for $j=n-1$, hence at most $N(h)^2$.
\end{proof}

\subsection*{Seminorms with bounded multiplications}
In the rest of this section $N$ is any Hilbert seminorm on the complex functions on $\Omega$ that satisfies \eqref{eq:mult} for all $h$ and all $i$. By Lemma~\ref{lem:mult} the seminorm \eqref{eq:N} of a filtration is an example. The induction of Lemma~\ref{lem:induction} also needs the restrictions of such seminorms to the functions that vanish on half of the cube. The \emph{normalized diagonal} of $N$ is the function
\begin{equation}\label{eq:diag}
 m(x)=2^n\,N(\mathbf 1_{\{x\}})^2\qquad(x\in\Omega).
\end{equation}

When $N$ is a norm, the bound of Lemma~\ref{lem:angle} is known. Multiplication by $x_i$ is an involution of the space of functions on $\Omega$, and by \eqref{eq:mult} its norm $s$ with respect to $N$ is at most $r^{-1}$. Its two eigenspaces are the space of the functions that vanish outside $\{x_i=1\}$ and the space of the functions that vanish outside $\{x_i=-1\}$. The sine of the angle between the two eigenspaces is $2/(s+s^{-1})$ by \cite[Corollary~2.3\,(c)]{BL}, so the cosine of this angle is $(s^2-1)/(s^2+1)\le(r^{-2}-1)/(r^{-2}+1)=c$, which is the bound of the lemma.

The seminorm of a filtration of $L_2(W)$ vanishes on the functions supported on $\{W=0\}$, so it is a norm only when $W$ has no zero. For a weight $W$ with a zero the bound of Lemma~\ref{lem:angle} is needed for a seminorm.

\begin{lemma}\label{lem:angle}
Let $N$ satisfy \eqref{eq:mult}, let $1\le i\le n$, and let $u$ and $v$ be functions on $\Omega$ that vanish
outside $\{x_i=1\}$ and outside $\{x_i=-1\}$, respectively. Then
\[
 \abs{\langle u,v\rangle_N}\le c\,N(u)\,N(v).
\]
\end{lemma}

\begin{proof}
Since $x_i(u+v)=u-v$, \eqref{eq:mult} gives $N(u-v)^2\le r^{-2}N(u+v)^2$, that is,
\[
 N(u)^2+N(v)^2-2\operatorname{Re}\langle u,v\rangle_N\le r^{-2}\bigl(N(u)^2+N(v)^2+2\operatorname{Re}\langle u,v\rangle_N\bigr).
\]
Since $c=\frac{r^{-2}-1}{r^{-2}+1}$, collecting the terms with $\operatorname{Re}\langle u,v\rangle_N$ and dividing by $2\,(r^{-2}+1)$ gives
\begin{equation}\label{eq:anglereal}
 -\operatorname{Re}\langle u,v\rangle_N\le\frac c2\bigl(N(u)^2+N(v)^2\bigr).
\end{equation}

If $N(u)=0$ or $N(v)=0$, then $\langle u,v\rangle_N=0$ by the Cauchy--Schwarz inequality. Otherwise let $\zeta$ be a complex number of modulus $1$ with $\zeta\langle v,u\rangle_N=-\abs{\langle u,v\rangle_N}$. The functions $u/N(u)$ and $\zeta v/N(v)$ vanish outside $\{x_i=1\}$ and outside $\{x_i=-1\}$, so \eqref{eq:anglereal} holds for them. Its right side is then $\frac c2(1+1)=c$, because $N$ takes the value $1$ at both functions. Its left side is
\[
 -\operatorname{Re}\frac{\langle\zeta v,u\rangle_N}{N(u)\,N(v)}=-\operatorname{Re}\frac{\zeta\,\langle v,u\rangle_N}{N(u)\,N(v)}=\frac{\abs{\langle u,v\rangle_N}}{N(u)\,N(v)} ,
\]
because $\operatorname{Re}\langle u,\zeta v\rangle_N=\operatorname{Re}\langle\zeta v,u\rangle_N$. Hence $\abs{\langle u,v\rangle_N}\le c\,N(u)\,N(v)$.
\end{proof}

\begin{lemma}\label{lem:induction}
Let $N$ be a Hilbert seminorm on the functions on $\Omega=\{-1,1\}^n$ that satisfies \eqref{eq:mult}, with
normalized diagonal $m$. Then for every $h\colon\Omega\to\C$,
\begin{equation}\label{eq:induction}
 N(h)^2\le(1+c)^n\,\norm{\sqrt m\,h}_{1+r^2}^2 .
\end{equation}
\end{lemma}

\begin{proof}
We use induction on $n$. For $n=0$ the cube is a point, $m$ is the number $N(1)^2$, and both sides of \eqref{eq:induction} are $m\abs h^2$. Let $n\ge1$ and suppose the lemma holds for $n-1$ signs, for the same $r$.

\emph{Step 1: the two halves of the cube.} Write $\Omega=\Omega'\times\{-1,1\}$. For $\epsilon=\pm1$ and a function $g$ on $\Omega'$ let $g^{[\epsilon]}$ be the function on $\Omega$ that is $g(x')$ at $(x',\epsilon)$ and $0$ at $(x',-\epsilon)$, and put $N_\epsilon(g)=N(g^{[\epsilon]})$. Then $N_\epsilon$ is a Hilbert seminorm on the functions on $\Omega'$. It satisfies \eqref{eq:mult} for $i<n$, because $(x_ig)^{[\epsilon]}=x_ig^{[\epsilon]}$. Its normalized diagonal is
$2^{n-1}N(\mathbf 1_{\{(x',\epsilon)\}})^2=\frac12m(x',\epsilon)$. 

\emph{Step 2: the induction hypothesis on each half.} Let $h_\epsilon=h(\cdot,\epsilon)$, and let
\[
 A=\norm{\sqrt{m(\cdot,1)}\,h_1}_{1+r^2},\qquad B=\norm{\sqrt{m(\cdot,-1)}\,h_{-1}}_{1+r^2},
\]
with the norms of the cube $\Omega'$. The induction hypothesis for the seminorm $N_1$ and the function $h_1$ gives
\[
 N(h_1^{[1]})^2=N_1(h_1)^2\le(1+c)^{n-1}\,\norm{\sqrt{m(\cdot,1)/2}\;h_1}_{1+r^2}^2=(1+c)^{n-1}\,\frac{A^2}2 .
\]
In the same way $N(h_{-1}^{[-1]})^2\le(1+c)^{n-1}B^2/2$.

\emph{Step 3: the angle between the two halves.} We have $h=h_1^{[1]}+h_{-1}^{[-1]}$, and the two summands vanish outside $\{x_n=1\}$ and outside $\{x_n=-1\}$. By Lemma~\ref{lem:angle} with $i=n$ for the cross term $2\operatorname{Re}\langle h_1^{[1]},h_{-1}^{[-1]}\rangle_N$ of $N(h)^2$, and then by Step~2,
\[
 N(h)^2\le N(h_1^{[1]})^2+N(h_{-1}^{[-1]})^2+2c\,N(h_1^{[1]})\,N(h_{-1}^{[-1]})\le(1+c)^{n-1}\,\frac{A^2+B^2+2c\,AB}2 .
\]

\emph{Step 4: the two-point inequality.} By \eqref{eq:c},
\[
 \frac{A^2+B^2+2c\,AB}2=(1+c)\Bigl[\Bigl(\frac{A+B}2\Bigr)^2+r^2\Bigl(\frac{A-B}2\Bigr)^2\Bigr] .
\]
On the right the coefficient of $A^2+B^2$ is $(1+c)(1+r^2)/4=\frac12$ and the coefficient of $AB$ is $(1+c)(1-r^2)/2=c$. We apply the two-point inequality \eqref{eq:twopoint} with $t_1=1+r^2$, $t_2=2$, $\rho=r$, $\beta_0=\frac{A+B}2$ and $\beta_1=\frac{A-B}2$. The square of its left side is the bracket $\beta_0^2+r^2\beta_1^2$, and since $\beta_0+\beta_1=A$ and $\beta_0-\beta_1=B$, the bracket is at most $\bigl(\frac12(A^{1+r^2}+B^{1+r^2})\bigr)^{2/(1+r^2)}$. Here $\frac12(A^{1+r^2}+B^{1+r^2})=\E\abs{\sqrt m\,h}^{1+r^2}$, because the mean over $\Omega$ is the average of the means over the two halves. With Step~3 this gives
\[
 N(h)^2\le(1+c)^{n-1}\,(1+c)\,\bigl(\E\abs{\sqrt m\,h}^{1+r^2}\bigr)^{2/(1+r^2)}=(1+c)^n\,\norm{\sqrt m\,h}_{1+r^2}^2 .\qedhere
\]
\end{proof}

\section{Proof of Theorem~\ref{thm:upper} from a bound for the diagonal}\label{sec:upper}

\subsection*{The parameters}
In this section and in Section~\ref{sec:diagonal} the exponents satisfy $1\le p\le2$ and $q>p$ unless other exponents are named. Put
\begin{equation}\label{eq:params}
 a=\frac qp>1,\qquad r=(2a-1)^{-1/2},\qquad c=\frac{1-r^2}{1+r^2}=1-\frac1a,\qquad\alpha=\frac p{2-p}\in[1,\infty],
\end{equation}
with $\alpha=\infty$ for $p=2$. Since $a>1$, we have $0<r<1$, and Section~\ref{sec:seminorm} applies with these values of $r$ and $c$.

The parameters satisfy
\begin{equation}\label{eq:relations}
 (1+c)\,a=r^{-2},\qquad\frac{2r^2}{1+r^2}=\frac1a,\qquad\frac{1+r^2}{4r^2}=\frac a2,\qquad
 \frac1{1+r^2}=\frac1{q'}+\frac1{2a\alpha},
\end{equation}
where $1/(2a\alpha)=0$ for $p=2$. The formula $c=1-\frac1a$ of \eqref{eq:params} and the first three relations follow from $r^{-2}=2a-1$, because $\frac{1-r^2}{1+r^2}=\frac{r^{-2}-1}{r^{-2}+1}=\frac{2a-2}{2a}$ and $1+r^{-2}=2a$. For the last relation, $\frac1{1+r^2}=\frac{2a-1}{2a}=1-\frac1{2a}$, $\frac1{q'}=1-\frac1q$, and $\frac1{2a\alpha}=\frac{2-p}{2q}=\frac1q-\frac1{2a}$. With these values the number
$r^{-d}$ is the constant of Theorem~\ref{thm:upper}:
\[
 r^{-d}=\Bigl(\frac{2q}p-1\Bigr)^{d/2}.
\]

For a weight $W$ let $N_W$ be the seminorm \eqref{eq:N} of the degree filtration of $L_2(W)$, with the number $r$
of \eqref{eq:params}, and let $m_W(x)=2^nN_W(\mathbf 1_{\{x\}})^2$ be its normalized diagonal. If $W(x)=0$, then $\mathbf 1_{\{x\}}$ vanishes on $S_W$ and $m_W(x)=0$. For every $x$ the inequality $N_W(h)\ge\norm h_W$ with $h=\mathbf 1_{\{x\}}$ gives
\[
 m_W(x)\ge2^n\,\norm{\mathbf 1_{\{x\}}}_W^2=2^n\,\E\bigl[W\,\mathbf 1_{\{x\}}\bigr]=W(x),
\]
so $m_W\ge W$. 

For the constant weight $W=1$ the functions $\chi_S$ are orthonormal in $L_2(W)$, and $V_k$ is spanned by those with $\abs S\le k$. Thus $\Pi_k$ keeps the terms with $\abs S=k$ of the expansion of a function. The point mass at $x$ is $\mathbf 1_{\{x\}}=2^{-n}\sum_S\chi_S(x)\chi_S$, with $\binom nk$ terms for the sets of size $k$, each with a coefficient $\pm2^{-n}$. So $\norm{\Pi_k\mathbf 1_{\{x\}}}_W^2=\binom nk2^{-2n}$, and by the binomial formula and $1+r^{-2}=2a$,
\begin{equation}\label{eq:constantweight}
 m_1(x)=2^n\sum_{k=0}^nr^{-2k}\binom nk2^{-2n}=\Bigl(\frac{1+r^{-2}}2\Bigr)^n=a^n .
\end{equation}

\begin{proposition}\label{prop:diagonal}
For every weight $W$ on $\Omega$,
\begin{equation}\label{eq:diagonal}
 \norm{m_W}_{a\alpha}\le a^n\,\norm W_\alpha ,
\end{equation}
where for $p=2$ both norms are maxima.
\end{proposition}

For constant weights \eqref{eq:diagonal} is an equality, by \eqref{eq:constantweight} and because $m_{\tau W}=\tau\,m_W$ for a constant $\tau>0$. Proposition~\ref{prop:diagonal} is proved in Section~\ref{sec:diagonal}.

\begin{corollary}\label{cor:N}
For every weight $W$ and every $h\colon\Omega\to\C$,
\begin{equation}\label{eq:Nbound}
 N_W(h)^2\le r^{-2n}\,\norm W_\alpha\,\norm h_{q'}^2 .
\end{equation}
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:mult} the seminorm $N_W$ satisfies \eqref{eq:mult}, so Lemma~\ref{lem:induction} applies to it:
\begin{align*}
 N_W(h)^2&\by{Lemma~\ref{lem:induction}}{\le}(1+c)^n\,\norm{\sqrt{m_W}\,h}_{1+r^2}^2
 \by{H\"older}{\le}(1+c)^n\,\norm{m_W}_{a\alpha}\,\norm h_{q'}^2\\
 &\by{Prop.~\ref{prop:diagonal}}{\le}(1+c)^n\,a^n\,\norm W_\alpha\,\norm h_{q'}^2 .
\end{align*}
H\"older's inequality is used in the form
\[
 \norm{\sqrt{m_W}\,h}_{1+r^2}\le\norm{\sqrt{m_W}}_{2a\alpha}\,\norm h_{q'}=\norm{m_W}_{a\alpha}^{1/2}\,\norm h_{q'} ,
\]
where $\frac1{1+r^2}=\frac1{2a\alpha}+\frac1{q'}$ by \eqref{eq:relations}. Since $(1+c)\,a=r^{-2}$, this is \eqref{eq:Nbound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper} for $1\le p\le2$]
We use duality as in \cite[Proposition~1]{EZ}. For $q=p$ the two sides of \eqref{eq:upper} are equal, so let $q>p$. Let $f\colon\Omega\to\C$ have degree at most $d$. If $d>n$, then $f$ has degree at most $n$ and $r^{-n}\le r^{-d}$, so it is enough to prove \eqref{eq:upper} with $n$ in place of $d$. Hence we may assume $d\le n$, $f\ne0$ and $\norm f_p=1$.

\emph{Step 1: the weight $W$ and the function $g$.} Take the weight
\[
 W=\abs f^{2-p} ,
\]
which is the constant $1$ for $p=2$. Then $\norm W_\alpha=1$, since $\E\,W^\alpha=\E\abs f^p=1$ for $p<2$ by $(2-p)\,\alpha=p$, and $\max W=1$ for $p=2$. On the set $S_W$ put $g=\chi f/W$. For $p<2$ the set $S_W$ is $\{f\ne0\}$, and
\[
 \norm g_W^2=\E\Bigl[\mathbf 1_{\{f\ne0\}}\frac{\abs f^2}W\Bigr]=\E\abs f^p=1 ;
\]
for $p=2$ we have $S_W=\Omega$, $g=\chi f$ and $\norm g_W^2=\E\abs f^2=1$.

\emph{Step 2: the function $g$ is orthogonal to $V_{n-d-1}$.} For every function $\vartheta$ on $\Omega$,
\[
 \langle g,\vartheta\rangle_W=\E\bigl[\mathbf 1_{S_W}\,\chi f\,\overline\vartheta\bigr]=\E\,\chi f\,\overline\vartheta,
\]
because $f$ vanishes outside $S_W$. By \eqref{eq:chi} the mean $\E\,\chi f\,\overline\vartheta$ is $0$ if $\deg\vartheta\le n-d-1$. Therefore $g$ is orthogonal in $L_2(W)$ to the space $V_{n-d-1}$ of the degree filtration. 

\emph{Step 3: duality.} For every $h\colon\Omega\to\C$,
\[
 \abs{\E\,\chi f\,\overline h}\by{Step 2}{=}\abs{\langle g,h\rangle_W}\le\norm g_W\,D_{n-d-1}(h)
 \by{\eqref{eq:tail}}{\le}r^{\,n-d}\,N_W(h)\by{Cor.~\ref{cor:N}}{\le}r^{-d}\,\norm h_{q'} .
\]
For the first inequality, $\langle g,h\rangle_W=\langle g,h-v\rangle_W$ for every $v\in V_{n-d-1}$ by Step~2, and
the infimum of $\norm{h-v}_W$ over these $v$ is $D_{n-d-1}(h)$, so the Cauchy--Schwarz inequality applies. The
other two inequalities use \eqref{eq:tail} with $j=n-d$, and $\norm g_W=\norm W_\alpha=1$. Since $\norm f_q=\norm{\chi f}_q$ is the supremum of $\abs{\E\,\chi f\,\overline h}$ over the $h$ with $\norm h_{q'}\le1$, the chain gives $\norm f_q\le r^{-d}=r^{-d}\norm f_p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper} for $p>2$]
Let $k=\lfloor p\rfloor\ge2$. The function $f^k$ has degree at most $kd$, and $1\le p/k<2$. The case already
proved, for the function $f^k$ and the exponents $p/k\le q/k$, gives
\[
 \norm f_q^k=\norm{f^k}_{q/k}\le\Bigl(\frac{2q}p-1\Bigr)^{kd/2}\norm{f^k}_{p/k}=\Bigl(\frac{2q}p-1\Bigr)^{kd/2}\norm f_p^k ,
\]
because $2(q/k)/(p/k)-1=2q/p-1$. The $k$-th root of this inequality is \eqref{eq:upper}.
\end{proof}

For an even integer $p$ the same computation can be made with the power $f^{p/2}$ in place of $f^{\lfloor p\rfloor}$, and with the exponents $2\le2q/p$. It then uses Theorem~\ref{thm:upper} for $p=2$ only, which is the inequality \eqref{eq:bonami}.

\subsection*{Values in a Hilbert space}
For functions with values in a Hilbert space Theorem~\ref{thm:normed}\,\textup{(b)} also follows from
Theorem~\ref{thm:upper} for real functions, by the following standard lemma.

\begin{lemma}\label{lem:hilbert}
Let $1\le p\le q<\infty$ and $C>0$, and suppose that $\norm f_q\le C\norm f_p$ for all real functions $f$ on
$\Omega$ of degree at most $d$. Then the same inequality holds for all functions of degree at most $d$ on $\Omega$
with values in a real or complex Hilbert space $H$, where $\norm f_s=(\E\norm{f}_H^s)^{1/s}$.
\end{lemma}

\begin{proof}
Let $E$ be the real span of the coefficients $\widehat f(S)$, a real vector space of finite dimension that contains the values of $f$. We give $E$ the inner product $\operatorname{Re}\langle\cdot,\cdot\rangle_H$, whose norm is the norm of $H$. Let
$\Gamma$ be a standard Gaussian vector in $E$ and $L(v)=\operatorname{Re}\langle v,\Gamma\rangle_H$. For every
$v\in E$ the variable $L(v)$ is a centred real Gaussian with variance $\norm v_H^2$, so
$(\E_\Gamma\abs{L(v)}^q)^{1/q}=\kappa_q\norm v_H$, where $\kappa_q>0$ is the $L_q$ norm of a standard real Gaussian variable. 

The map $L$ is real linear, so $L\circ f=\sum_SL(\widehat f(S))\,\chi_S$ is a real function of degree at most $d$ for every value of $\Gamma$. Hence
\[
 \kappa_q\,\norm f_q=\bigl(\E_\Gamma\norm{L\circ f}_q^q\bigr)^{1/q}\le C\bigl(\E_\Gamma\norm{L\circ f}_p^q\bigr)^{1/q}
 \le C\,\Bigl(\E\bigl(\E_\Gamma\abs{L\circ f}^q\bigr)^{p/q}\Bigr)^{1/p}=C\,\kappa_q\,\norm f_p .
\]
The two equalities hold because $\E_\Gamma\abs{L(f(x))}^q=\kappa_q^q\,\norm{f(x)}_H^q$ at every point $x$ of $\Omega$; in the first one the means over $\Gamma$ and over the cube are exchanged. The first inequality is the hypothesis for the real function $L\circ f$, for each value of $\Gamma$. The second is Minkowski's inequality in $L_{q/p}$ for the mean over $x\in\Omega$ of the functions $\Gamma\mapsto\abs{L(f(x))}^p$. Dividing by $\kappa_q$ gives $\norm f_q\le C\norm f_p$.
\end{proof}

\section{The diagonal bound}\label{sec:diagonal}

The parameters are those of \eqref{eq:params}, and the measure $\mu_r$ and the function $\lambda$ are those of Section~\ref{sec:prelim} for this $r$. By \eqref{eq:params}, \eqref{eq:relations} and \eqref{eq:lambdafacts},
\begin{equation}\label{eq:lambdaa}
 (1-\lambda)\,d\mu_r=c\,\frac{d\theta}{2\pi}\qquad\text{and}\qquad\int\lambda^2\,d\mu_r=\frac1a .
\end{equation}

\subsection*{Analytic families}
In this subsection $W$ is any weight, $(V_k)$ is any filtration of $L_2(W)$, $0<r<1$ is any number, and $N$ is the seminorm \eqref{eq:N}.

\begin{lemma}\label{lem:family}
Let $R>1$, and for $\abs w<R$ and $y\in\Omega$ let
\[
 G(w,y)=\sum_{k\ge0}w^kG_k(y)
\]
be a convergent power series in $w$ whose coefficients are functions $G_k$ on $\Omega$ with restrictions to $S_W$
in $V_k$, where $V_k=L_2(W)$ for $k>n$. Let $h=G(r,\cdot)$. Then
\begin{equation}\label{eq:family}
 N(h)^2\le\int\E\bigl[W(y)\,\abs{G(w,y)}^2\bigr]\,d\mu_r(w),
\end{equation}
the mean being over $y$.
\end{lemma}

\begin{proof}
For $\abs w<R$ the series of $G(w,\cdot)$ converges at every point $y$, so it converges in the finite-dimensional space $L_2(W)$, and a linear map may be applied to it term by term. Fix $0\le j\le n$. For $k<j$ the restriction of $G_k$ to $S_W$ lies in $V_k\subset V_{j-1}$, so $\Pi_jG_k=0$. Hence
\[
 \Pi_jG(w,\cdot)=\sum_{k\ge j}w^k\,\Pi_jG_k=w^jA_j(w),\qquad A_j(w)=\sum_{k\ge j}w^{k-j}\,\Pi_jG_k .
\]
The power series $A_j$ converges for $\abs w<R$, because $w^jA_j(w)$ is the convergent series of $\Pi_jG(w,\cdot)$. Thus $A_j$ is an analytic function on $\{\abs w<R\}$ with values in $L_2(W)$, and $A_j(r)=r^{-j}\,\Pi_jG(r,\cdot)=r^{-j}\,\Pi_jh$.

By \eqref{eq:meanvalue} for the function $A_j$, the triangle inequality for the integral, and the Cauchy--Schwarz inequality for the probability $\mu_r$,
\[
 r^{-2j}\norm{\Pi_jh}_W^2=\Bigl\lVert\int A_j\,d\mu_r\Bigr\rVert_W^2\le\int\norm{A_j(w)}_W^2\,d\mu_r(w)
 =\int\norm{\Pi_jG(w,\cdot)}_W^2\,d\mu_r(w),
\]
where the first equality uses $A_j(r)=r^{-j}\,\Pi_jh$ and the last one uses $\abs w=1$ on the circle. Summing over $0\le j\le n$ gives \eqref{eq:family}, by \eqref{eq:N} and because $\sum_j\norm{\Pi_jv}_W^2=\norm v_W^2=\E\bigl[W\abs v^2\bigr]$ for every $v\in L_2(W)=V_n$.
\end{proof}

\subsection*{An extension of the point mass}
To bound $m_W(x)$ by Lemma~\ref{lem:family} we need a family $G$ with $G(r,\cdot)=\mathbf 1_{\{x\}}$. We construct one for each vector $b\in[-1,1]^n$. Let $x\in\Omega$ and $b=(b_1,\dots,b_n)\in[-1,1]^n$. For each $i$ let $\sigma_i\in[-r,r]$ be the number with
\begin{equation}\label{eq:sigma}
 \frac{\sigma_i}{1+\sigma_i^2}=\frac{r\,b_i}{1+r^2} ;
\end{equation}
it exists and is unique because $\sigma\mapsto\sigma/(1+\sigma^2)$ increases on $[-1,1]$ and maps $[-r,r]$ onto $[-\frac r{1+r^2},\frac r{1+r^2}]$, an interval that contains $r\,b_i/(1+r^2)$ since $\abs{b_i}\le1$. For $\abs w<1/r$ and $y\in\Omega$ put
\begin{equation}\label{eq:KE}
 K_b(w,y)=\prod_{i=1}^n\frac{1+\sigma_i\,w\,y_i}{\sqrt{1+\sigma_i^2}},\qquad
 E_x(w,y)=\prod_{i=1}^n\frac{1+(w/r)\,x_iy_i}2 .
\end{equation}

For $\abs w<1/r$ we have $\abs{\sigma_iwy_i}<1$, so each factor $1+\sigma_iwy_i$ has positive real part. We define
\[
 \ln K_b(w,y)=\sum_{i=1}^n\Bigl(\operatorname{Log}(1+\sigma_iwy_i)-\frac12\ln(1+\sigma_i^2)\Bigr),
\]
with the principal logarithm $\operatorname{Log}$. The function $w\mapsto\ln K_b(w,y)$ is analytic on $\{\abs w<1/r\}$ and real for real $w$, and its exponential is $K_b(w,y)$. For $p<2$ define
\begin{equation}\label{eq:G}
 G_{x,b}(w,y)=E_x(w,y)\,\exp\Bigl(\frac{\ln K_b(r,x)-\ln K_b(w,y)}\alpha\Bigr),
\end{equation}
and for $p=2$ put $G_{x,b}=E_x$.

\begin{lemma}\label{lem:extension}
\textup{(a)} $G_{x,b}(r,y)=\mathbf 1_{\{x\}}(y)$.

\textup{(b)} $G_{x,b}(w,y)=\sum_{k\ge0}w^kG_k(y)$ for $\abs w<1/r$, where $G_k$ is a function of degree at most $k$.

\textup{(c)} For $\abs w=1$,
\[
 \abs{K_b(w,y)}^2=\prod_{i=1}^n(1+\lambda\,b_iy_i),\qquad
 \abs{E_x(w,y)}^2=\Bigl(\frac a2\Bigr)^n\prod_{i=1}^n(1+\lambda\,x_iy_i),
\]
with $\lambda=\lambda(w)$ as in \eqref{eq:lambda}.

\textup{(d)} $\displaystyle2\ln K_b(r,x)=\sum_{i=1}^n\int\ln\bigl(1+\lambda\,b_ix_i\bigr)\,d\mu_r$.
\end{lemma}

\begin{proof}
(a) $E_x(r,y)=\prod_i\frac12(1+x_iy_i)=\mathbf 1_{\{x\}}(y)$. Hence $G_{x,b}(r,y)=0$ for $y\ne x$. At $y=x$ the exponential factor of \eqref{eq:G} is $1$ for $w=r$, so $G_{x,b}(r,x)=1$.

(b) Expanding the product over $i$ gives
\[
 E_x(w,y)=2^{-n}\sum_{T\subset[n]}(w/r)^{\abs T}\,\chi_T(x)\,\chi_T(y).
\]
So $E_x$ is a polynomial in $w$ whose coefficient of $w^k$ is $2^{-n}r^{-k}\sum_{\abs T=k}\chi_T(x)\,\chi_T$, a function of degree at most $k$. For $p=2$, where $G_{x,b}=E_x$, this proves (b).

Let $p<2$. The exponential factor of \eqref{eq:G} is $\prod_i(1+\sigma_iwy_i)^{-1/\alpha}$ times a number that does not depend on $w$ and $y$. Each factor $(1+\sigma_iwy_i)^{-1/\alpha}$ is a power series in $\sigma_iwy_i$ that converges for $\abs w<1/r$, where $\abs{\sigma_iwy_i}<1$. In the product of these $n$ series the coefficient of $w^k$ is a combination of the monomials $\prod_iy_i^{k_i}$ with $\sum_ik_i=k$. Since $y_i^2=1$, such a monomial is $\chi_T$ for the set $T$ of the $i$ with $k_i$ odd, and $\abs T\le k$. Hence the exponential factor is a power series $\sum_kw^kF_k(y)$ with $F_k$ of degree at most $k$. In its product with $E_x$ the coefficient of $w^k$ is the sum over $0\le j\le k$ of the coefficient of $w^j$ in $E_x$ times $F_{k-j}$, and each of these products has degree at most $j+(k-j)=k$.

(c) Let $w=e^{\mathrm i\theta}$ and $y_i=\pm1$. Then $\abs{1+\sigma_iwy_i}^2=1+\sigma_i^2+2\sigma_iy_i\cos\theta$. By \eqref{eq:sigma} and \eqref{eq:lambda},
\[
 2\sigma_i\cos\theta=(1+\sigma_i^2)\,\frac{2r\cos\theta}{1+r^2}\,b_i=(1+\sigma_i^2)\,\lambda\,b_i ,
\]
so $\abs{1+\sigma_iwy_i}^2=(1+\sigma_i^2)(1+\lambda\,b_iy_i)$. The product over $i$ is the first formula. For the second formula,
\[
 \abs{1+(w/r)\,x_iy_i}^2=1+r^{-2}+2r^{-1}x_iy_i\cos\theta=r^{-2}(1+r^2)(1+\lambda\,x_iy_i).
\]
Thus each factor of $\abs{E_x}^2$ is $\frac{1+r^2}{4r^2}(1+\lambda\,x_iy_i)$, and $\frac{1+r^2}{4r^2}=\frac a2$ by \eqref{eq:relations}.

(d) The function $w\mapsto\ln\abs{K_b(w,x)}^2=2\operatorname{Re}\ln K_b(w,x)$ is harmonic on $\{\abs w<1/r\}$ and
equals $2\ln K_b(r,x)$ at $w=r$. Since $1/r>1$, \eqref{eq:meanvalue} gives
\[
 2\ln K_b(r,x)=\int\ln\abs{K_b(w,x)}^2\,d\mu_r(w),
\]
and by (c) with $y=x$ the integrand is $\sum_i\ln(1+\lambda\,b_ix_i)$.
\end{proof}

Since $\abs\lambda<1$, for every $w$ on the circle the function $y\mapsto\prod_i(1+\lambda x_iy_i)$ is positive. Its mean over $y$ is $1$, because the coordinates of $y$ are independent and each factor has mean $1$. Therefore
\[
 dQ_x(w,y)=\prod_{i=1}^n\bigl(1+\lambda(w)\,x_iy_i\bigr)\,d\mu_r(w)\,dU(y)
\]
is a probability measure on the product of the circle and $\Omega$.

\begin{lemma}\label{lem:pointbound}
Let $W$ be a weight, $x\in\Omega$ and $b\in[-1,1]^n$. Then $m_W(x)\le a^n\max W$, and for $p<2$
\begin{equation}\label{eq:pointbound}
 \Bigl(\frac{m_W(x)}{a^n}\Bigr)^\alpha\le K_b(r,x)^2\int\E\Bigl[W(y)^\alpha\prod_{i=1}^n\frac{1+\lambda\,x_iy_i}{1+\lambda\,b_iy_i}\Bigr]\,d\mu_r(w),
\end{equation}
the mean being over $y$.
\end{lemma}

\begin{proof}
We have $E_x=G_{x,0}$: for $p<2$ because $b=0$ gives $\sigma_i=0$ and $K_0=1$, and for $p=2$ by definition. Thus Lemma~\ref{lem:extension}\,(a) and~(b) hold for $E_x$ as well as for $G_{x,b}$, and Lemma~\ref{lem:family} applies to both functions, with $R=1/r$, the degree filtration and $h=\mathbf 1_{\{x\}}$. For $E_x$ it gives the first inequality in
\[
 m_W(x)=2^nN_W(\mathbf 1_{\{x\}})^2\le2^n\int\E\bigl[W\abs{E_x}^2\bigr]d\mu_r=a^n\int W\,dQ_x\le a^n\max W .
\]
The equality is Lemma~\ref{lem:extension}\,(c) and the definition of $Q_x$, with $2^n(a/2)^n=a^n$. The last inequality holds because $Q_x$ is a probability.

Let $p<2$. The exponential factor of \eqref{eq:G} has the modulus $\bigl(K_b(r,x)/\abs{K_b(w,y)}\bigr)^{1/\alpha}$, because $\ln K_b(r,x)$ is real and $\operatorname{Re}\ln K_b(w,y)=\ln\abs{K_b(w,y)}$. Hence
\[
 \abs{G_{x,b}(w,y)}^2=\abs{E_x(w,y)}^2\,K_b(r,x)^{2/\alpha}\,\abs{K_b(w,y)}^{-2/\alpha},
\]
and the computation above with $G_{x,b}$ in place of $E_x$ gives
\[
 \frac{m_W(x)}{a^n}\le K_b(r,x)^{2/\alpha}\int\frac{W(y)}{\abs{K_b(w,y)}^{2/\alpha}}\,dQ_x(w,y) .
\]
Since $\alpha\ge1$, Jensen's inequality for the probability $Q_x$ gives
\[
 \Bigl(\frac{m_W(x)}{a^n}\Bigr)^\alpha\le K_b(r,x)^2\Bigl(\int\frac{W}{\abs{K_b}^{2/\alpha}}\,dQ_x\Bigr)^\alpha\le K_b(r,x)^2\int\frac{W^\alpha}{\abs{K_b}^2}\,dQ_x .
\]
By the definition of $Q_x$ and Lemma~\ref{lem:extension}\,(c) for $\abs{K_b}^2$, the last integral is the integral of \eqref{eq:pointbound}.
\end{proof}

\subsection*{The choice of the vector $b$}
The bound \eqref{eq:pointbound} holds for every vector $b$, and the vector may be different at different points $x$. Let $P$ be a probability on $\Omega$, and let $b_i(x_{<i})$ be its conditional means \eqref{eq:bias}. For $x\in\Omega$ write $b(x)=(b_1(x_{<1}),\dots,b_n(x_{<n}))$. This vector lies in $[-1,1]^n$, so \eqref{eq:pointbound} holds at $x$ with $b=b(x)$.

\begin{lemma}\label{lem:P}
Let $X$ be a random point of $\Omega$ with law $P$.

\textup{(a)} For every $w$ on the circle and every $y\in\Omega$,
\[
 \E_P\prod_{i=1}^n\frac{1+\lambda\,X_iy_i}{1+\lambda\,b_i(X_{<i})\,y_i}=1 .
\]

\textup{(b)} $\displaystyle2\,\E_P\ln K_{b(X)}(r,X)\le\frac{D(P\|U)}a$.
\end{lemma}

\begin{proof}
(a) The denominators are at least $1-\abs\lambda>0$, and the $i$-th factor depends on $X_1,\dots,X_i$ only. By \eqref{eq:bias} the conditional mean of $1+\lambda X_ny_n$ given $X_{<n}$ is $1+\lambda\,b_n(X_{<n})\,y_n$. (Prefixes of probability $0$ do not affect the mean.) So the conditional mean of the last factor given $X_{<n}$ is $1$, and the mean of the product of the $n$ factors equals the mean of the product of the first $n-1$ factors. Repeating this for the factors $n-1,\dots,1$ gives the value $1$.

(b) By Lemma~\ref{lem:extension}\,(d),
\[
 2\,\E_P\ln K_{b(X)}(r,X)=\sum_{i=1}^n\int\E_P\ln\bigl(1+\lambda\,b_i(X_{<i})\,X_i\bigr)\,d\mu_r .
\]
Fix $i$, a point $w$ of the circle and a prefix $x_{<i}$ of positive probability, and let $\beta=b_i(x_{<i})$. Given $X_{<i}=x_{<i}$, the sign $X_i$ is $1$ with probability $\frac{1+\beta}2$ and $-1$ with probability $\frac{1-\beta}2$, so the conditional mean of $\ln(1+\lambda\beta X_i)$ is
\[
 \frac{1+\beta}2\ln(1+\lambda\beta)+\frac{1-\beta}2\ln(1-\lambda\beta)
 =\phi(\lambda\beta)+(1-\lambda)\,\beta\operatorname{artanh}(\lambda\beta).
\]
For the equality, \eqref{eq:phi} gives $\phi(\lambda\beta)$ as the same combination of $\ln(1+\lambda\beta)$ and $\ln(1-\lambda\beta)$ with the weights $\frac{1+\lambda\beta}2$ and $\frac{1-\lambda\beta}2$. The weights differ by $\frac{1+\beta}2-\frac{1+\lambda\beta}2=\frac{(1-\lambda)\beta}2$ and by its negative, and $\ln\frac{1+\lambda\beta}{1-\lambda\beta}=2\operatorname{artanh}(\lambda\beta)$.

By \eqref{eq:lambdaa} the integral of the second term against $\mu_r$ is $c\,\beta\int_0^{2\pi}\operatorname{artanh}(\lambda\beta)\,\frac{d\theta}{2\pi}$,
which is $0$ because $\lambda$ changes sign under $\theta\mapsto\theta+\pi$ and $\operatorname{artanh}$ is odd. By
\eqref{eq:philambda} and \eqref{eq:lambdaa}, $\int\phi(\lambda\beta)\,d\mu_r\le\phi(\beta)\int\lambda^2d\mu_r=\phi(\beta)/a$.
So the integral over the circle of the conditional mean is at most $\phi(\beta)/a$. Taking the mean over the prefix and summing over $i$, we find that $2\,\E_P\ln K_{b(X)}(r,X)$ is at most $\frac1a\sum_i\E_P\phi(b_i(X_{<i}))$, which is $D(P\|U)/a$ by the chain rule \eqref{eq:chain}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:diagonal}]
For $p=2$ the assertion is $\max m_W\le a^n\max W$, which is the first statement of Lemma~\ref{lem:pointbound}. Let $p<2$. If $W=0$, then $m_W=0$ and both sides of \eqref{eq:diagonal} vanish. So let $W\ne0$. Then $m_W$ is not identically $0$, because $m_W\ge W$.

\emph{Step 1: a probability $P$ on the cube.} Let $P$ be the probability on $\Omega$ with
\[
 P(x)=\frac{m_W(x)^{a\alpha}}{2^nZ},\qquad Z=\E\,m_W^{a\alpha}>0 .
\]
Let $b(x)=(b_1(x_{<1}),\dots,b_n(x_{<n}))$ be the vector of the conditional means \eqref{eq:bias} of $P$.

\emph{Step 2: the mean of the logarithm of \eqref{eq:pointbound}.} If $P(x)>0$, then $m_W(x)>0$, and both sides of \eqref{eq:pointbound} at $x$ with $b=b(x)$ are positive. We take logarithms and then the mean over a random point $X$ with law $P$:
\[
 \alpha\,\E_P\ln\frac{m_W(X)}{a^n}\le2\,\E_P\ln K_{b(X)}(r,X)+\E_P\ln\int\E\Bigl[W(y)^\alpha\prod_{i=1}^n\frac{1+\lambda\,X_iy_i}{1+\lambda\,b_i(X_{<i})\,y_i}\Bigr]d\mu_r .
\]

\emph{Step 3: the two terms on the right.} The first term is at most $D(P\|U)/a$ by Lemma~\ref{lem:P}\,(b). In the second term write $I(X)$ for the integral under the logarithm. Jensen's inequality for the concave function $\ln$ gives $\E_P\ln I(X)\le\ln\E_PI(X)$. In $\E_PI(X)$ the mean $\E_P$ can be taken inside the integral over the circle and inside the mean over $y$, and there Lemma~\ref{lem:P}\,(a) replaces the product by $1$. Therefore $\E_PI(X)=\int\E\,W^\alpha\,d\mu_r=\E\,W^\alpha$, and the second term is at most $\ln\E\,W^\alpha$. With these two bounds, and after multiplication by $a$, the inequality of Step~2 becomes
\[
 a\alpha\,\E_P\ln m_W(X)-a\alpha\,n\ln a\le D(P\|U)+a\ln\E\,W^\alpha .
\]

\emph{Step 4: the entropy of $P$.} Since $2^nP(x)=m_W(x)^{a\alpha}/Z$,
\[
 D(P\|U)=\E_P\ln\bigl(2^nP(X)\bigr)=\E_P\ln\frac{m_W(X)^{a\alpha}}Z=a\alpha\,\E_P\ln m_W(X)-\ln Z .
\]
With this value the terms $a\alpha\,\E_P\ln m_W(X)$ in the inequality of Step~3 cancel, and we get
\[
 \ln Z\le a\alpha\,n\ln a+a\ln\E\,W^\alpha .
\]
Since $Z=\norm{m_W}_{a\alpha}^{a\alpha}$ and $\E\,W^\alpha=\norm W_\alpha^\alpha$, this is the logarithm of \eqref{eq:diagonal} raised to the power $a\alpha$.
\end{proof}

\section{A shorter proof for the first moment}\label{sec:first}

For $p=1$ Theorem~\ref{thm:upper} reads
\begin{equation}\label{eq:first}
 \norm f_q\le(2q-1)^{d/2}\,\norm f_1\qquad(1\le q<\infty,\ \deg f\le d).
\end{equation}

In this case a single number replaces the diagonal $m_W$. With the weight $W=\abs f$ the constant function
$1$ satisfies $N_W(1)^2=\E\abs f$, and an induction over the coordinates bounds $N_W(h)$ by
$r^{-n}\norm h_{q'}\,N_W(1)$. The induction step is an inequality for four nonnegative numbers, which follows from
the two-point inequality between the exponents $2$ and $2q$.

Fix $1<q<\infty$ and put
\begin{equation}\label{eq:firstparams}
 r=(2q-1)^{-1/2},\qquad c=\frac{1-r^2}{1+r^2}=\frac1{q'} ;
\end{equation}
these are the values in \eqref{eq:params} for $p=1$.

\begin{lemma}\label{lem:foursigns}
For all real numbers $s_1,s_2,A_1,A_2\ge0$,
\begin{equation}\label{eq:foursigns}
 s_1^2A_1^2+s_2^2A_2^2+2c\,s_1s_2A_1A_2\le r^{-2}\Bigl(\frac{s_1^{q'}+s_2^{q'}}2\Bigr)^{2/q'}\bigl(A_1^2+A_2^2-2c\,A_1A_2\bigr).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: reduction to two variables.} Both sides are homogeneous of degree $2$ in $(s_1,s_2)$ and in
$(A_1,A_2)$. If $s_1=s_2=0$ or $A_1=A_2=0$, the left side is $0$, and the right side is not negative because
$A_1^2+A_2^2-2c\,A_1A_2\ge(1-c)(A_1^2+A_2^2)$. Otherwise $s_1+s_2>0$ and $A_1+A_2>0$, so by homogeneity we may
assume $s_1+s_2=2$ and $A_1+A_2=2$, and write $s_1=1+v$, $s_2=1-v$,
$A_1=1+\tau$, $A_2=1-\tau$ with $\abs v\le1$, $\abs\tau\le1$. Then $s_1A_1+s_2A_2=2(1+\tau v)$ and
$s_1A_1-s_2A_2=2(\tau+v)$. For real $X,Y$,
\[
 X^2+Y^2\pm2c\,XY=\frac{1\pm c}2(X+Y)^2+\frac{1\mp c}2(X-Y)^2,\qquad\text{and}\qquad\frac{1-c}{1+c}=r^2 .
\]
The upper signs with $X=s_1A_1$ and $Y=s_2A_2$ show that the left side of \eqref{eq:foursigns} is
$2(1+c)\bigl[(1+\tau v)^2+r^2(\tau+v)^2\bigr]$. The lower signs with $X=A_1$ and $Y=A_2$, where $X+Y=2$ and
$X-Y=2\tau$, show that the last factor on the right is $2(1+c)(r^2+\tau^2)$. For a uniform sign $\varepsilon$ we
have $\frac12(s_1^{q'}+s_2^{q'})=\E\abs{1+v\varepsilon}^{q'}$. After division by $2(1+c)$ the inequality to be proved
is therefore
\begin{equation}\label{eq:reduced}
 (1+\tau v)^2+r^2(\tau+v)^2\le\Bigl(1+\frac{\tau^2}{r^2}\Bigr)\bigl(\E\abs{1+v\varepsilon}^{q'}\bigr)^{2/q'} .
\end{equation}

\emph{Step 2: the norm of a matrix.} The left side of \eqref{eq:reduced} is the squared length of the vector
$(1+\tau v,\,r(\tau+v))$, which is obtained by applying the symmetric matrix
\[
 T=\begin{pmatrix}1&rv\\ rv&r^2\end{pmatrix}
\]
to the vector $(1,\tau/r)$, whose squared length is $1+\tau^2/r^2$. Thus \eqref{eq:reduced} follows if the norm of $T$
is at most $(\E\abs{1+v\varepsilon}^{q'})^{1/q'}$.

The matrix $T$ is positive semidefinite, since its diagonal entries are positive and its determinant is
$r^2(1-v^2)\ge0$. Hence the norm of $T$ is the maximum of its quadratic form over the real unit vectors
$(\xi,\eta)$, and this form is
\[
 \xi^2+2rv\,\xi\eta+r^2\eta^2=\E\bigl[(1+v\varepsilon)(\xi+r\eta\,\varepsilon)^2\bigr]
 \le\bigl(\E\abs{1+v\varepsilon}^{q'}\bigr)^{1/q'}\bigl(\E\abs{\xi+r\eta\,\varepsilon}^{2q}\bigr)^{1/q}
\]
by Hölder's inequality with the exponents $q'$ and $q$; here $1+v\varepsilon\ge0$ because $\abs v\le1$. The two-point
inequality \eqref{eq:twopoint} with $t_1=2$, $t_2=2q$, $\rho=r=(2q-1)^{-1/2}$, $\beta_0=\xi$ and $\beta_1=\eta$ gives
\[
 \bigl(\E\abs{\xi+r\eta\,\varepsilon}^{2q}\bigr)^{1/q}\le\E(\xi+\eta\varepsilon)^2=\xi^2+\eta^2=1 .
\]
Hence the norm of $T$ is at most $(\E\abs{1+v\varepsilon}^{q'})^{1/q'}$, which gives \eqref{eq:reduced}.
\end{proof}

\begin{lemma}\label{lem:firstinduction}
Let $N$ be a Hilbert seminorm on the functions on $\Omega=\{-1,1\}^n$ with $N(x_ih)\le r^{-1}N(h)$ for all $h$ and
$i$. Then for every $h\colon\Omega\to\C$,
\[
 N(h)\le r^{-n}\,\norm h_{q'}\,N(1).
\]
\end{lemma}

\begin{proof}
Induction on $n$; for $n=0$ both sides are $\abs h\,N(1)$. Let $n\ge1$, and suppose the lemma holds for $n-1$ signs.
As in the proof of Lemma~\ref{lem:induction}, write $\Omega=\Omega'\times\{-1,1\}$ and $h_\epsilon=h(\cdot,\epsilon)$
for $\epsilon=\pm1$, and for a function $g$ on $\Omega'$ let $N_\epsilon(g)=N(g^{[\epsilon]})$, where $g^{[\epsilon]}$
is $g(x')$ at $(x',\epsilon)$ and $0$ at $(x',-\epsilon)$. Then $N_1$ and $N_{-1}$ are Hilbert seminorms with
$N_\epsilon(x_ig)\le r^{-1}N_\epsilon(g)$ for $i<n$.

Put $A_1=N_1(1)$ and $A_2=N_{-1}(1)$; these are the values of $N$ at the indicator functions of the
two halves $\{x_n=1\}$ and $\{x_n=-1\}$. Let $s_1=\norm{h_1}_{q'}$ and $s_2=\norm{h_{-1}}_{q'}$, with the norms of
$\Omega'$. By the induction hypothesis $N_1(h_1)\le r^{-(n-1)}s_1A_1$ and $N_{-1}(h_{-1})\le r^{-(n-1)}s_2A_2$.

The function $h$ is the sum of $h_1^{[1]}$ and $h_{-1}^{[-1]}$, and the function $1$ is the sum of the two indicator
functions. In the expansions of $N(h)^2$ and $N(1)^2$, Lemma~\ref{lem:angle} bounds the absolute value of the mixed
term by $2c\,N_1(h_1)N_{-1}(h_{-1})$ and by $2c\,A_1A_2$, respectively. Therefore
\[
 N(h)^2\le r^{-2(n-1)}\bigl(s_1^2A_1^2+s_2^2A_2^2+2c\,s_1s_2A_1A_2\bigr),\qquad N(1)^2\ge A_1^2+A_2^2-2c\,A_1A_2 .
\]
Since $\frac12(s_1^{q'}+s_2^{q'})=\E\abs h^{q'}$, Lemma~\ref{lem:foursigns} bounds the first bracket, and we get
\[
 N(h)^2\le r^{-2(n-1)}\,r^{-2}\,\norm h_{q'}^2\bigl(A_1^2+A_2^2-2c\,A_1A_2\bigr)\le r^{-2n}\,\norm h_{q'}^2\,N(1)^2 .\qedhere
\]
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{thm:upper} for $p=1$]
For $q=1$ the two sides of \eqref{eq:first} are equal, so let $1<q<\infty$. As in Section~\ref{sec:upper} we may
assume $\deg f\le d\le n$, $f\ne0$ and $\norm f_1=1$. Take the weight $W=\abs f$ and the seminorm $N_W$ of the degree
filtration, with the $r$ of \eqref{eq:firstparams}. The constant function $1$ lies in $V_0$, so $\Pi_01=1$ and
$\Pi_k1=0$ for $k\ge1$, and $N_W(1)^2=\norm1_W^2=\E\abs f=1$. By Lemmas~\ref{lem:mult}
and~\ref{lem:firstinduction}, $N_W(h)\le r^{-n}\norm h_{q'}$ for every $h$, which is \eqref{eq:Nbound} for $p=1$ and
this $W$.

The rest is as in Section~\ref{sec:upper}. The function $g=\chi f/\abs f$ on $\{f\ne0\}$ has $\norm g_W^2=\E\abs f=1$
and is orthogonal in $L_2(W)$ to $V_{n-d-1}$ by \eqref{eq:chi}. By \eqref{eq:tail} with $j=n-d$, for every $h$,
\[
 \abs{\E\,\chi f\,\overline h}=\abs{\langle g,h\rangle_W}\le D_{n-d-1}(h)\le r^{\,n-d}N_W(h)\le r^{-d}\norm h_{q'} .
\]
The supremum of the left side over the $h$ with $\norm h_{q'}\le1$ is $\norm{\chi f}_q=\norm f_q$. This gives
\[
 \norm f_q\le r^{-d}=(2q-1)^{d/2}\,\norm f_1 .\qedhere
\]
\end{proof}

\section{Maxima of several functions and values in normed spaces}\label{sec:normed}

The norm of a function with values in a normed space is a maximum of absolute values of scalar functions, and the
proof of Theorem~\ref{thm:upper} carries over to such maxima.

\begin{proof}[Proof of Theorem~\ref{thm:normed}]

\emph{Part \textup{(a)}, the case $1\le p\le2$.} For $q=p$ or $F=0$ there is nothing to prove, and $d$ may be replaced by
$\min(d,n)$ as in Section~\ref{sec:upper}; so let $q>p$, $d\le n$ and $F\ne0$, and normalize $\norm F_p=1$. We use the parameters
\eqref{eq:params}.

\emph{Step 1: the weight and the filtration.} Let $S=\{F>0\}$, and take the weight $W=F^{2-p}$ on $S$ and $W=0$
outside $S$; for $p=2$ this weight is the indicator function of $S$. Thus $S$ is the set $S_W$ of
Section~\ref{sec:seminorm}. We have $\norm W_\alpha=1$: for $p<2$ because $(2-p)\,\alpha=p$ and $\E F^p=1$, and for
$p=2$ because the maximum of $W$ is $1$.

On $S$ put $u_j=f_j/F$, so that
$\abs{u_j}\le1$, and for each $x\in S$ some $j$ has $\abs{u_j(x)}=1$. Let
\[
 V_k=\operatorname{span}\{u_j\vartheta:\ 1\le j\le J,\ \deg\vartheta\le k\}\subset L_2(W),\qquad V_{-1}=\{0\} .
\]
These spaces form a filtration, since they increase, $x_iV_{k-1}\subset V_k$, and $V_n=L_2(W)$: the point mass at $x\in S$ is $u_j\mathbf 1_{\{x\}}/u_j(x)$ for a $j$ with
$u_j(x)\ne0$, and $\mathbf 1_{\{x\}}$ has degree at most $n$.

Let $N$ be the seminorm \eqref{eq:N} of this filtration, and let $m$ be the normalized diagonal of $N$. By
Lemma~\ref{lem:mult} the seminorm $N$ satisfies \eqref{eq:mult}, so Lemma~\ref{lem:induction} gives
\begin{equation}\label{eq:normedinduction}
 N(h)^2\le(1+c)^n\norm{\sqrt m\,h}_{1+r^2}^2 .
\end{equation}

\emph{Step 2: the diagonal.} We prove the bounds of Lemma~\ref{lem:pointbound} for $m$ in place of $m_W$. If
$x\notin S$, then $\mathbf 1_{\{x\}}$ vanishes on $S$, so $m(x)=0$ and both bounds of the lemma hold. Let $x\in S$, choose $j$ with $\abs{u_j(x)}=1$, and for $b\in[-1,1]^n$ consider
\[
 \widetilde G(w,y)=\frac{u_j(y)}{u_j(x)}\,G_{x,b}(w,y)\qquad(y\in S),
\]
and $\widetilde G(w,y)=0$ for $y\notin S$.
By Lemma~\ref{lem:extension}\,(b) the coefficient of $w^k$ in $\widetilde G$ is, on $S$, the product of $u_j$ and a
function of degree at most $k$, so this coefficient lies in $V_k$. By Lemma~\ref{lem:extension}\,(a) the function
$\widetilde G(r,\cdot)$ is the point mass at $x$. Finally $\abs{\widetilde G}\le\abs{G_{x,b}}$ on $S$, because
$\abs{u_j}\le1$ and $\abs{u_j(x)}=1$. Hence Lemma~\ref{lem:family}, for the filtration $(V_k)$ and the family
$\widetilde G$, gives
\[
 m(x)\le2^n\int\E\bigl[W\,\abs{G_{x,b}}^2\bigr]\,d\mu_r ,
\]
and the same with $E_x$ in place of $G_{x,b}$. From this inequality on, the proof of Lemma~\ref{lem:pointbound} uses
only the formulas of Lemma~\ref{lem:extension}\,(c) and Jensen's inequality, so the two bounds of
Lemma~\ref{lem:pointbound} hold for $m$.

The proof of Proposition~\ref{prop:diagonal} uses two properties of the diagonal: the bounds of
Lemma~\ref{lem:pointbound}, and that the diagonal is not identically $0$ when $W\ne0$. The second holds for $m$
because $N(h)\ge\norm h_W$ by \eqref{eq:Ndist}, so that $m\ge W$ on $\Omega$. Hence
$\norm m_{a\alpha}\le a^n\norm W_\alpha=a^n$. As in Corollary~\ref{cor:N}, \eqref{eq:normedinduction}, H\"older's
inequality and $(1+c)\,a=r^{-2}$ give
\[
 N(h)^2\le(1+c)^n\,\norm m_{a\alpha}\,\norm h_{q'}^2\le(1+c)^n\,a^n\,\norm h_{q'}^2=r^{-2n}\,\norm h_{q'}^2 .
\]

\emph{Step 3: duality.} On $S$ put $g=\chi F/W$. Then $\norm g_W^2=\E[\mathbf 1_SF^2/W]=\E F^p=1$. For $1\le j\le J$ and $\deg\vartheta\le n-d-1$,
\[
 \langle g,u_j\vartheta\rangle_W=\E\bigl[\mathbf 1_S\,\chi F\,\overline{u_j\vartheta}\bigr]=\E\,\chi\,\overline{f_j\vartheta}=0,
\]
where the second equality holds because $F\,\overline{u_j}=\overline{f_j}$ on $S$ and $f_j=0$ outside $S$, and the
last mean is $0$ because $\deg(f_j\vartheta)\le n-1$ and $\chi=\chi_{[n]}$ is orthogonal to all functions of degree at most
$n-1$. Therefore $g$ is orthogonal to $V_{n-d-1}$. Since $\norm g_W=1$, for every $h$,
\[
 \abs{\E\,\chi F\,\overline h}=\abs{\langle g,h\rangle_W}\le D_{n-d-1}(h)\le r^{\,n-d}N(h)\le r^{-d}\norm h_{q'},
\]
by \eqref{eq:tail} with $n-d$ in place of $j$ and by Step 2. The supremum of the left side over the $h$ with $\norm h_{q'}\le1$ is
$\norm{\chi F}_q=\norm F_q$, so $\norm F_q\le r^{-d}=(2q/p-1)^{d/2}\,\norm F_p$.

\emph{Part \textup{(a)}, the case $p>2$.} Let $k=\lfloor p\rfloor$, so that $1\le p/k<2$. We have $F^k=\max_j\abs{f_j^k}$, and the functions $f_j^k$ have
degree at most $kd$. The first case, for these functions and the exponents $p/k\le q/k$, gives
\[
 \norm F_q^k=\norm{F^k}_{q/k}\le\Bigl(\frac{2q}p-1\Bigr)^{kd/2}\norm{F^k}_{p/k}=\Bigl(\frac{2q}p-1\Bigr)^{kd/2}\norm F_p^k .
\]

\emph{Part \textup{(b)}.} Let $f\colon\Omega\to E$ have degree at most $d$, where $E$ is a normed space over
$\R$ or $\C$. For each of the finitely many values $v$ of $f$ choose a linear functional $\ell_v$ on $E$ of norm at
most $1$ with $\ell_v(v)=\norm v_E$, which exists by the Hahn--Banach theorem. The scalar functions $\ell_v\circ f$
have degree at most $d$. At every $x\in\Omega$ we have $\abs{\ell_v(f(x))}\le\norm{f(x)}_E$ for all $v$, with equality
for $v=f(x)$, so
\[
 \norm{f(x)}_E=\max_v\abs{\ell_v(f(x))} .
\]
So part \textup{(b)} for $f$ is part \textup{(a)} for the functions $\ell_v\circ f$.
\end{proof}

\section{The lower bound and Gaussian space}\label{sec:lower}

The lower bound comes from the polynomials $P_d(x)=H_d(\sqrt{2/p}\,x)$ in one Gaussian variable, where $H_d$ is the
Hermite polynomial of degree $d$. For $t=p$ and $t=q$ the norm of $P_d$ in $L_t$ of the Gaussian measure is, up to
constants and powers of $d+1$, the square root of the second moment of $H_d$ under the centred Gaussian measure with
variance $t/p$. This second moment is $d!$ for $t=p$, and for $t=q$ it is $d!\,(2q/p-1)^d$ up to a constant and a power of $d+1$, by a computation with the generating function of the Hermite polynomials.

For $p=2$ these examples are the Hermite polynomials themselves, and the base is known \cite[Remark~4]{IT}. For $p=1$
they are the polynomials $H_d(\sqrt2\,x)$; the squares of Hermite polynomials give the same base, by Ivanisvili and
Xie \cite{IX} for $q=2$ and by the same computation for all $q$ (Section~\ref{sec:earlier}).

For $v>0$ let $\gamma_v$ be the centred Gaussian probability on $\R$ with variance $v$, and $\gamma=\gamma_1$. The
Hermite polynomials $H_k$, $k\ge0$, are defined by the generating function
\[
 \exp\Bigl(sx-\frac{s^2}2\Bigr)=\sum_{k\ge0}H_k(x)\,\frac{s^k}{k!} .
\]
The polynomial $H_k$ has degree $k$ and leading coefficient $1$. The mean of $\exp(\tau x)$ under $\gamma$ is
$\exp(\tau^2/2)$, so the mean under $\gamma$ of the product of two generating functions, with the parameters $s$ and $z$, is $\exp\bigl(\frac{(s+z)^2}2-\frac{s^2+z^2}2\bigr)=\exp(sz)$. Comparing the coefficients of $s^kz^l$ gives
\[
 \int H_kH_l\,d\gamma=0\quad(k\ne l),\qquad\int H_k^2\,d\gamma=k! .
\]
In particular $H_k$ is orthogonal in $L_2(\gamma)$ to the polynomials of smaller degree.

\begin{lemma}\label{lem:variance}
For $v\ge1$ and $d\ge0$,
\[
 \int H_d^2\,d\gamma_v=d!\,I_d(v),\qquad I_d(v)=\int_0^{2\pi}\bigl(v+(v-1)\cos\theta\bigr)^d\,\frac{d\theta}{2\pi},
\]
and
\[
 \frac{(2v-1)^d}{2\pi\sqrt{d+1}}\le I_d(v)\le(2v-1)^d .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: the formula.} The mean of $\exp(\tau x)$ under $\gamma_v$ is $\exp(v\tau^2/2)$. Hence the mean under $\gamma_v$ of the product of the
generating functions with the parameters $s$ and $z$ is
\[
 \exp\Bigl(\frac{v\,(s+z)^2}2-\frac{s^2+z^2}2\Bigr)=\exp\Bigl(\frac{(v-1)(s^2+z^2)}2+v\,sz\Bigr).
\]
The coefficient of $s^dz^d$ in this mean is $\int H_d^2\,d\gamma_v/(d!)^2$. The right side is the product of the
exponentials of $\frac{v-1}2s^2$, $\frac{v-1}2z^2$ and $v\,sz$. A term with $s^dz^d$ takes the same power $j$ of $s^2$
and of $z^2$ from the first two series and the power $d-2j$ of $sz$ from the third, so the coefficient is
\[
 \sum_{j=0}^{\lfloor d/2\rfloor}\frac1{(j!)^2}\Bigl(\frac{v-1}2\Bigr)^{2j}\frac{v^{d-2j}}{(d-2j)!} .
\]
Multiplication by $d!$ gives
\[
 \frac1{d!}\int H_d^2\,d\gamma_v=\sum_{j=0}^{\lfloor d/2\rfloor}\frac{d!}{(j!)^2(d-2j)!}\,v^{d-2j}\Bigl(\frac{v-1}2\Bigr)^{2j},
\]
which by the multinomial formula is the constant term of
\[
 \Bigl(v+\frac{v-1}2\bigl(e^{\mathrm i\theta}+e^{-\mathrm i\theta}\bigr)\Bigr)^d=\bigl(v+(v-1)\cos\theta\bigr)^d .
\]
The mean over $\theta$ is this constant term, so the sum is $I_d(v)$.

\emph{Step 2: the bounds.} Since $v\ge1$, we have $1\le v+(v-1)\cos\theta\le2v-1$. Thus the integrand of $I_d(v)$ is
positive and at most $(2v-1)^d$, which gives the upper bound. For $\abs\theta\le(d+1)^{-1/2}$ we use
$\cos\theta\ge1-\theta^2/2$ and Bernoulli's inequality $(1-u)^d\ge1-du$ for $0\le u\le1$:
\[
 v+(v-1)\cos\theta\ge(2v-1)-(v-1)\frac{\theta^2}2\ge(2v-1)\Bigl(1-\frac{\theta^2}2\Bigr),\qquad
 \Bigl(1-\frac{\theta^2}2\Bigr)^d\ge1-\frac d{2(d+1)}\ge\frac12 .
\] Since the integrand is positive, $I_d(v)$ is at least the integral over
$\abs\theta\le(d+1)^{-1/2}$, which is at least $\frac{2(d+1)^{-1/2}}{2\pi}\cdot\frac12\,(2v-1)^d$.
\end{proof}

\subsection*{Polynomials times a Gaussian factor}
In this subsection $\norm g_t$ is the norm of $L_t(\R)$ with respect to Lebesgue measure. For the functions
$g(y)=P(y)\,e^{-y^2/4}$, where $P$ is a polynomial of degree at most $d$, any two of these norms differ at most by a
constant and a power of $d+1$. Inequalities of this kind are known for a large class of weights; see
\cite[Theorem~9.1]{Lu}. Lemma~\ref{lem:nikolskii} has explicit constants for the weight $e^{-y^2/4}$.

For $1\le t\le\infty$ put
\[
 \delta_t=\Bigl\lvert\frac1{2t}-\frac14\Bigr\rvert\le\frac14 .
\]

\begin{lemma}\label{lem:nikolskii}
Let $d\ge0$ and $g(y)=P(y)\,e^{-y^2/4}$ with a complex polynomial $P$ of degree at most $d$. Then for
$1\le t\le\infty$,
\[
 \frac14\,(d+1)^{-\delta_t}\,\norm g_2\le\norm g_t\le4\,(d+1)^{\delta_t}\,\norm g_2 .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: multiplication by $y$ and differentiation.} The functions
\[
 e_k(y)=(2\pi)^{-1/4}(k!)^{-1/2}H_k(y)\,e^{-y^2/4}\qquad(k\ge0)
\]
are orthonormal in $L_2(\R)$, because $\int H_kH_l\,d\gamma$ is $0$ for $k\ne l$ and $k!$ for $k=l$, and
$e_0,\dots,e_d$ are a basis of the space of the functions $g$ of the lemma.

Differentiating the generating function
$\exp(sy-s^2/2)=\sum_{k\ge0}H_k(y)\,s^k/k!$ in $s$ and in $y$ gives $yH_k=H_{k+1}+kH_{k-1}$ and $H_k'=kH_{k-1}$. Since $2e_k'$ is $(2\pi)^{-1/4}(k!)^{-1/2}(2H_k'-yH_k)\,e^{-y^2/4}$
and $2H_k'-yH_k=kH_{k-1}-H_{k+1}$, these relations give, with $e_{-1}=0$,
\[
 y\,e_k=\sqrt{k+1}\,e_{k+1}+\sqrt k\,e_{k-1},\qquad2\,e_k'=\sqrt k\,e_{k-1}-\sqrt{k+1}\,e_{k+1} .
\]
Let $g=\sum_kc_ke_k$, with $c_k=0$ unless $0\le k\le d$. The coefficient of $e_j$ in $yg$ is
$\sqrt j\,c_{j-1}+\sqrt{j+1}\,c_{j+1}$, so by $\abs{a+b}^2\le2\abs a^2+2\abs b^2$
\[
 \norm{yg}_2^2\le2\sum_j\bigl(j\abs{c_{j-1}}^2+(j+1)\abs{c_{j+1}}^2\bigr)=2\sum_k(2k+1)\abs{c_k}^2\le4\,(d+1)\norm g_2^2 .
\]
The coefficient of $e_j$ in $2g'$ is $\sqrt{j+1}\,c_{j+1}-\sqrt j\,c_{j-1}$, so in the same way
$\norm{2g'}_2^2\le4\,(d+1)\norm g_2^2$, that is, $\norm{g'}_2\le(d+1)^{1/2}\norm g_2$.

\emph{Step 2: the upper bound for $t=\infty$ and $t=1$.} Since $g$ tends to $0$ at $-\infty$,
\[
 \abs{g(y)}^2=2\operatorname{Re}\int_{-\infty}^y\overline g\,g'\le2\,\norm g_2\,\norm{g'}_2\le2\,(d+1)^{1/2}\norm g_2^2,
 \qquad\text{so}\qquad\norm g_\infty\le\sqrt2\,(d+1)^{1/4}\norm g_2 .
\]
With $\omega(y)=1+y^2/(d+1)$, the Cauchy--Schwarz inequality gives
\[
 \norm g_1\le\Bigl(\int\abs g^2\omega\Bigr)^{1/2}\Bigl(\int\frac{dy}{\omega}\Bigr)^{1/2}
 \le\sqrt5\,\norm g_2\cdot\sqrt{\pi}\,(d+1)^{1/4}\le4\,(d+1)^{1/4}\norm g_2 ,
\]
since $\int\abs g^2\omega=\norm g_2^2+\norm{yg}_2^2/(d+1)\le5\norm g_2^2$, $\int dy/\omega=\pi\,(d+1)^{1/2}$ and
$\sqrt{5\pi}<4$. As $\delta_1=\delta_\infty=\frac14$, these are the upper bounds for $t=\infty$ and $t=1$.

\emph{Step 3: the upper bound for the other $t$.} For $t=2$ the two norms are the same. For $2<t<\infty$ and for
$1<t<2$, H\"older's inequality and Step 2 give
\begin{align*}
 \norm g_t&\le\norm g_2^{2/t}\,\norm g_\infty^{1-2/t}\le(\sqrt2)^{1-2/t}\,(d+1)^{\frac14(1-\frac2t)}\,\norm g_2
 &&(2<t<\infty),\\
 \norm g_t&\le\norm g_1^{2/t-1}\,\norm g_2^{2-2/t}\le4^{2/t-1}\,(d+1)^{\frac14(\frac2t-1)}\,\norm g_2
 &&(1<t<2).
\end{align*}
Both powers of $d+1$ are $(d+1)^{\delta_t}$, and both constants are at most $4$.

\emph{Step 4: the lower bound.} Let $t'$ be the conjugate exponent of $t$, with $1'=\infty$ and $\infty'=1$. Then
$\frac1{2t'}-\frac14=\frac14-\frac1{2t}$, so $\delta_{t'}=\delta_t$. H\"older's inequality and the upper bound for
$t'$ give
\[
 \norm g_2^2\le\norm g_t\,\norm g_{t'}\le4\,(d+1)^{\delta_t}\,\norm g_t\,\norm g_2 .
\]
For $g\ne0$ division by $4\,(d+1)^{\delta_t}\norm g_2$ gives the lower bound.
\end{proof}

\begin{proposition}\label{prop:hermite}
Let $1\le p\le q<\infty$ and $d\ge0$, and let $P_d(x)=H_d(\sqrt{2/p}\,x)$. Then
\[
 \Bigl(\int\abs{P_d}^q\,d\gamma\Bigr)^{1/q}\ge\frac1{161}\,(d+1)^{-\frac14-\delta_p-\delta_q}\Bigl(\frac{2q}p-1\Bigr)^{d/2}\Bigl(\int\abs{P_d}^p\,d\gamma\Bigr)^{1/p}.
\]
\end{proposition}

\begin{proof}
\emph{Step 1: from $\gamma$ to Lebesgue measure.} For $t=p$ and $t=q$ let
\[
 \psi_t(y)=P_d(\sqrt{t/2}\,y)\,e^{-y^2/4}=H_d(\sqrt{t/p}\,y)\,e^{-y^2/4} .
\]
Then
\[
 \int\abs{\psi_t}^t\,dy=\sqrt{\frac{4\pi}t}\int\abs{P_d}^t\,d\gamma,\qquad
 \int\abs{\psi_t}^2\,dy=\sqrt{2\pi}\int H_d^2\,d\gamma_{t/p}=\sqrt{2\pi}\;d!\;I_d(t/p).
\]
The first formula is the substitution $x=\sqrt{t/2}\,y$, for which $ty^2/4=x^2/2$. In the second,
$\abs{\psi_t(y)}^2=H_d(\sqrt{t/p}\,y)^2e^{-y^2/2}$, and $\sqrt{t/p}\,y$ has the law $\gamma_{t/p}$ when $y$ has the
law $\gamma$; the last equality is Lemma~\ref{lem:variance} with $v=t/p\ge1$.

\emph{Step 2: the ratio of the norms.} By Lemma~\ref{lem:nikolskii},
\[
 \norm{\psi_q}_q\ge\frac14\,(d+1)^{-\delta_q}\,\norm{\psi_q}_2,\qquad
 \norm{\psi_p}_p\le4\,(d+1)^{\delta_p}\,\norm{\psi_p}_2 .
\]
By Step 1 and $I_d(1)=1$ we have $\norm{\psi_q}_2/\norm{\psi_p}_2=\sqrt{I_d(q/p)}$, and therefore
\[
 \frac{\norm{P_d}_{L_q(\gamma)}}{\norm{P_d}_{L_p(\gamma)}}
 =\frac{(q/4\pi)^{1/(2q)}\,\norm{\psi_q}_q}{(p/4\pi)^{1/(2p)}\,\norm{\psi_p}_p}
 \ge\frac{(q/4\pi)^{1/(2q)}}{(p/4\pi)^{1/(2p)}}\cdot\frac{(d+1)^{-\delta_p-\delta_q}}{16}\cdot\sqrt{I_d(q/p)} .
\]

\emph{Step 3: the constants.} For $s\ge1$ we have
\[
 (4\pi)^{-1/2}\le(4\pi)^{-1/(2s)}\le\Bigl(\frac s{4\pi}\Bigr)^{1/(2s)}\le e^{1/(8\pi)},
\]
where the last inequality holds because $\ln(s/4\pi)\le s/(4\pi)$. So the first factor in Step 2 is at least
$(4\pi)^{-1/2}e^{-1/(8\pi)}\ge\frac14$. By Lemma~\ref{lem:variance},
\[
 \sqrt{I_d(q/p)}\ge(2\pi)^{-1/2}\,(d+1)^{-1/4}\Bigl(\frac{2q}p-1\Bigr)^{d/2} .
\]
The product of the constants is $\frac14\cdot\frac1{16}\cdot(2\pi)^{-1/2}=1/(64\sqrt{2\pi})$, and
$64\sqrt{2\pi}<161$.
\end{proof}

\subsection*{From Gaussian variables to signs}
The passage from Gaussian variables to signs by the central limit theorem is standard; see \cite{IT}, \cite{IX} and \cite{MO}.

\begin{lemma}\label{lem:clt}
Let $E$ be a finite-dimensional normed space over $\R$ or $\C$, and let $P\colon\R^k\to E$ be a polynomial of
degree at most $d$. For $m\ge1$ let $f_m$ be the function on $\{-1,1\}^{km}$ given by
\[
 f_m(x)=P\Bigl(\frac{x_{1,1}+\dots+x_{1,m}}{\sqrt m},\dots,\frac{x_{k,1}+\dots+x_{k,m}}{\sqrt m}\Bigr).
\]
Then $f_m$ has degree at most $d$, and for every $1\le t<\infty$ the norm
$\norm{f_m}_t=(\E\norm{f_m}_E^t)^{1/t}$ on the cube tends, as
$m\to\infty$, to $\bigl(\E\norm{P(G)}_E^t\bigr)^{1/t}$, where $G$ is a standard Gaussian vector in $\R^k$.
\end{lemma}

\begin{proof}
A monomial of degree $j$ in the sums $x_{i,1}+\dots+x_{i,m}$ is a combination of products of $j$ of the coordinates;
since $x_{i,l}^2=1$, each product is a function $\chi_S$ with $\abs S\le j$. Hence $\deg f_m\le d$.

Let $Y_m$ be the
vector of the $k$ normalized sums for a uniformly random $x$. By the central limit theorem $Y_m$ converges in law
to $G$, so $\norm{P(Y_m)}_E^t$ converges in law to $\norm{P(G)}_E^t$, because $y\mapsto\norm{P(y)}_E^t$ is
continuous. It remains to show that the means converge.

Each coordinate $Y$ of $Y_m$ satisfies $\E e^{\tau Y}=\cosh(\tau/\sqrt m)^m\le e^{\tau^2/2}$ for real $\tau$. Therefore $\E\,e^{\abs Y}\le\E e^Y+\E e^{-Y}\le2e^{1/2}$, and all moments of the Euclidean length $\abs{Y_m}$ are bounded
uniformly in $m$. Since $\norm{P(y)}_E\le C(1+\abs y)^d$ with a constant $C$ that depends on $P$, the variables
$\norm{P(Y_m)}_E^{2t}$ have uniformly bounded means. So the variables $\norm{P(Y_m)}_E^t$ are uniformly integrable,
and their means converge.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Let $d\ge1$. Apply Lemma~\ref{lem:clt} with $k=1$ and $P=P_d$ of Proposition~\ref{prop:hermite}: the functions
$f_m$ are real, have degree at most $d$, and $\norm{f_m}_q/\norm{f_m}_p$ tends to the ratio of
Proposition~\ref{prop:hermite}, which is at least $\frac1{161}(d+1)^{-3/4}(2q/p-1)^{d/2}$ because
$\delta_p,\delta_q\le\frac14$. Since $161<200$ and the limit is positive, for large $m$ (depending on $p$, $q$ and $d$) the function $f=f_m$, with
$n=m$, satisfies \eqref{eq:lower}.

If $0\le B<\sqrt{2q/p-1}$, then $\frac1{200}(d+1)^{-3/4}(2q/p-1)^{d/2}>B^d$ for all large $d$, because the ratio
$(2q/p-1)^{d/2}/B^d$ grows exponentially in $d$ when $B>0$. For such $d$ the function $f$ of \eqref{eq:lower}
violates $\norm f_q\le B^d\norm f_p$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:gauss}]
Let $P\colon\R^k\to E$ be a polynomial of degree at most $d$ with values in a normed space $E$. The values of $P$ lie in the span of its coefficients, which has finite dimension,
so we may assume that $E$ has finite dimension. By Lemma~\ref{lem:clt}, and by Theorem~\ref{thm:normed} for the
functions $f_m$,
\[
 \bigl(\E\norm{P(G)}_E^q\bigr)^{1/q}=\lim_m\norm{f_m}_q\le\Bigl(\frac{2q}p-1\Bigr)^{d/2}\lim_m\norm{f_m}_p
 =\Bigl(\frac{2q}p-1\Bigr)^{d/2}\bigl(\E\norm{P(G)}_E^p\bigr)^{1/p}.
\]
The second assertion follows from Proposition~\ref{prop:hermite}, because
$\frac14+\delta_p+\delta_q\le\frac34$.
\end{proof}

\section{Earlier bounds and open questions}\label{sec:earlier}

\subsection*{The first moment}
The bound $\norm f_2\le e^d\norm f_1$ is the case $p=1$ of the inequality
$\norm f_2\le(e^{2/p-1})^d\norm f_p$, $1\le p\le2$, of \cite[Theorem~9.22]{OD}; according to the notes in
\cite{OD} this theorem appears in Janson's book \cite{J}. The bounds with the bases
$2.69076$ and $2.408\ldots$ both come from complex hypercontractivity; see \cite[p.~3]{IX}.

The lower bound $C_*\ge\sqrt3$ is proved in \cite[Section~2.2]{IX} with the functions $H_k(S)^2$, where
$S=(x_1+\dots+x_m)/\sqrt m$ and $m\to\infty$, and with the asymptotics of the norms of Hermite polynomials due to
Larsson-Cohn \cite{LC}. According to \cite[p.~3]{IX}, the failure of $C_*=\sqrt2$ was known to some experts,
among them A.~Samorodnitsky.

The functions $H_k(S)^2$ also give the base $\sqrt{2q-1}$ as a lower bound for $p=1$ and every $q>1$. For $f=H_k^2$, a
polynomial of degree $d=2k$ in one Gaussian variable, the ratio of the Gaussian norms is
\[
 \frac{\norm f_q}{\norm f_1}=\frac{\norm{H_k}_{2q}^2}{\norm{H_k}_2^2},
\]
which grows like $(2q-1)^{d/2}$ up to a power of $d$, by the same asymptotics.

\subsection*{Values in a normed space}
The constant of \cite[Corollary~2]{EI}, for $1<p<q$ and values in a Banach space, is
$T_d\bigl(\sqrt{(q-1)/(p-1)}\bigr)$, where $T_d$ is the Chebyshev polynomial of degree $d$. This constant grows like the $d$-th power of
\[
 \sqrt{\frac{q-1}{p-1}}+\sqrt{\frac{q-p}{p-1}},
\]
which is larger than $\sqrt{2q/p-1}$ for all $1<p<q$, since its square is at least
$\frac{2q-p-1}{p-1}>\frac{2q-p}p$. By H\"older's inequality the constant can be lowered \cite[(67)]{EI}. For the history of moment comparison with values in a Banach space see \cite[Remark~19]{EI}.

For scalar functions and $1<p<q$ there is a better bound in \cite[Corollary~12]{EI}; its base is $2.131\ldots$
for $(p,q)=(3,6)$, where $\sqrt{2q/p-1}=\sqrt3$. For this pair \eqref{eq:bonami} for $f^2$ and H\"older's inequality
between the exponents $3$, $4$ and $6$ give the base $2$.

If $E$ is a Hilbert space and $p$ is an even integer, then Theorem~\ref{thm:normed}\,\textup{(b)} follows from \eqref{eq:bonami} and Lemma~\ref{lem:hilbert}. For a general normed space
Bonami's inequality for the noise operator still holds, by Borell (see \cite[(46)]{EI}), and the passage to
functions of degree at most $d$ uses that the parts of $f$ of different degrees are orthogonal, which is a
property of Hilbert spaces.

\subsection*{Homogeneous functions and holomorphic polynomials}
For scalar homogeneous functions of degree $d$ the constants of Ivanisvili and Tkocz \cite[Theorem~2]{IT} are at
most $(2q/p-1)^{d/2}$ for all $1\le p\le q$, with equality for $p=2$ and for $p=q$. An example is their constant
$e^{d/2}$ for $(p,q)=(1,2)$.

Their constant is $\exp((1/p-1/q)\,d)$ for $1\le p\le q\le2$, and $\exp(2/p-2/q)\le2q/p-1$: with $u=1-p/q$ the
left side is at most $e^{2u}$, and the right side is $\frac{1+u}{1-u}\ge e^{2u}$. For $2<p\le q$ it is
$((q-1)/(p-1))^{d/2}$, which comes from real hypercontractivity \cite[Remark~3]{IT}, and
\[
 \Bigl(\frac{2q}p-1\Bigr)-\frac{q-1}{p-1}=\frac{(q-p)(p-2)}{p\,(p-1)}\ge0 .
\]
The same comparison holds for $2\le p\le q$ and the constant $((q-1)/(p-1))^{d/2}$ of Borell for homogeneous
functions with values in a Banach space \cite[(51)]{EI}.

For $1\le p\le2<q$ their constant is $(q-1)^{d/2}$ if $1/p+1/q\le1$, and $q-1\le2q/p-1$. If $1/p+1/q>1$ it is
$(q-1)^{\kappa d/2}$ with $\kappa=\frac{q-p}{p\,(q-2)}$, and $(q-1)^\kappa\le2q/p-1$. For the proof put $t=1/p$. The
function $\ln(2qt-1)$ is concave on $[1/q,1]$, the function $\kappa\ln(q-1)=\frac{qt-1}{q-2}\ln(q-1)$ is linear,
and both vanish at $t=1/q$. So the inequality holds on $[1/q,1]$ if it holds at $t=1$, where it reads
$(q-1)\ln(q-1)\le(q-2)\ln(2q-1)$.

The two sides of the last inequality agree at $q=2$. The derivative in $q$ of the right side minus the left side
is $\ln\frac{2q-1}{q-1}-\frac3{2q-1}$. It equals $\ln3-1>0$ at $q=2$, and it increases for $q\ge2$, because its
derivative is $\frac6{(2q-1)^2}-\frac1{(2q-1)(q-1)}=\frac{4q-5}{(2q-1)^2(q-1)}>0$. So the right side is at least
the left side for $q\ge2$.

For $p\ne2$ and $d\ge2$ the polynomials $H_d(\sqrt{2/p}\,x)$ behind Theorem~\ref{thm:lower} combine several
degrees: in the basis of the Hermite polynomials their coefficient of $H_{d-2}$ is
$\binom d2(2/p)^{(d-2)/2}(2/p-1)$. Ivanisvili and Tkocz remark that their bounds extend, with other constants, to
all functions of degree at most $d$ \cite[Remark~7]{IT}.

For holomorphic polynomials the base is $\sqrt{q/p}$, on complex Gaussian space \cite[Theorem~5]{EI2} and, for
homogeneous polynomials, on the torus \cite[Theorem~2.1]{DM}; the inequality on the torus is due to Bayart, see
\cite[(12)]{DM}. For $1\le p<q$ the base $\sqrt{q/p}$ is smaller than the base
$\sqrt{2q/p-1}$ of Corollary~\ref{cor:gauss}.

\subsection*{Open questions}
Between \eqref{eq:upper} and \eqref{eq:lower} there is the factor $200\,(d+1)^{3/4}$, and the theorems leave the
best constant for a given $d$ open. In the question of \cite{MO} the bounds for $d\ge2$ are
\[
 \max\Bigl(2^{d/2},\ \frac{3^{d/2}}{200\,(d+1)^{3/4}}\Bigr)\le C_d\le3^{d/2} .
\]
For $(p,q)=(1,2)$ the proof of Theorem~\ref{thm:lower} gives the power $(d+1)^{-1/2}$ in place of $(d+1)^{-3/4}$,
since $\delta_1=\frac14$ and $\delta_2=0$ in Proposition~\ref{prop:hermite}, and for even $d$ the functions of
\cite{IX} give the same power \cite[Section~2.2]{IX}.

The value $C_1=\sqrt2$ comes from the Khintchine inequality with the constant of Szarek \cite{Sz},
see \cite[p.~3]{IX}, applied to $a_0x_0+\sum_ia_ix_i$ with an additional sign $x_0$; the absolute value of this
sum has the same law as that of $a_0+\sum_ia_ix_i$, because the signs $x_0x_i$ are independent and uniform.

For homogeneous functions and exponents outside the ranges $2\le p\le q$ and $1\le p\le2\le q$ with
$1/p+1/q\le1$, the least base is posed as an open problem in \cite[Remark~6]{IT}.

\linespread{1}\selectfont

\end{document}